\documentclass[12pt,a4paper]{article}
\usepackage[hmargin=27mm,top=23mm,bottom=25mm]{geometry}
\usepackage{amsmath,amsthm,microtype,needspace}
\usepackage[hidelinks,unicode]{hyperref}
\usepackage[T1]{fontenc}
\usepackage{newtxtext,newtxmath}

\hypersetup{pdftitle={The probability of a universal tensor square},pdfauthor={Zirun Nie},pdflang={en}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\numberwithin{equation}{section}
\AtBeginDocument{\fontsize{12bp}{19bp}\selectfont}
\begin{document}
\begin{center}
{\fontsize{18bp}{22bp}\selectfont\bfseries The probability of a universal tensor square\par}
\vspace{6pt}{\large Zirun Nie\par}
{\small Qiuzhen College, Tsinghua University\par}
\vspace{3pt}Version 1.0, 28 December 2026
\end{center}

\noindent\textbf{Abstract.}
We answer Open Problem~8.4 of Pak, Panova and Vallejo affirmatively.
The tensor square of the irreducible representation indexed by a
uniformly random self-conjugate partition of $n$ contains every
irreducible representation of $\mathfrak S_n$ with probability
\[
       1-\exp\!\left[-\left(\sqrt{\pi/\sqrt6}+o(1)\right)
                          n^{1/4}\sqrt{\log n}\right].
\]
The same estimate holds for simultaneous optimality of the
symmetric and exterior squares in the sense of Bessenrodt
and Bowman. It still holds when we require every allowed
constituent to occur with multiplicity at least its degree
times $e^{-Cn}$ for a sufficiently large constant $C$, and
when we prescribe which square contains the sign representation.
A single target with nearly equal rows has the same leading
rate of absence. Yet conditional on failure this target is
present with probability tending to one. A sharper estimate
for the logarithm of the failure probability locates the
minimum at a slightly smaller number of rows. We also
describe the source and the missing targets conditional on
failure.

\section{Universal tensor squares}
\label{sec:ppv-intro}

Let $\mathcal P_n$ be the set of partitions of $n$ and let
$S^\lambda$ denote the complex Specht module of shape
$\lambda\in\mathcal P_n$, with character $\chi^\lambda$ and
degree $f^\lambda$. The Kronecker coefficient
$g(\lambda,\rho,\mu)$ is the multiplicity of $S^\mu$ in
$S^\lambda\otimes S^\rho$ under the diagonal action of
$\mathfrak S_n$. Write
\[
      \Phi(\lambda)=\{\mu\in\mathcal P_n:g(\lambda,\lambda,\mu)>0\}.
\]
Call $\lambda$ universal if $\Phi(\lambda)=\mathcal P_n$.
Since tensoring with sign transposes the diagram, the sign
representation occurs in the square exactly when $\lambda=\lambda'$.

Pak, Panova and Vallejo \cite[\S8.3, Open Problem~8.4, p.~15 of the preprint]{PPV}
asked whether a random self-conjugate partition is universal
with probability tending to one. They proved the simultaneous
inclusion of all hooks with high probability
\cite[Theorem~8.5]{PPV}. We take the uniform law $\mathbb P_n$
on the $\operatorname{sc}(n)$ self-conjugate partitions and write
\[
   \mathcal F_n=\{\Phi(\lambda)\ne\mathcal P_n\},\qquad
   G_\mu=\{g(\lambda,\lambda,\mu)=0\},\qquad
   F_\mu=\{\lambda_1>|\lambda\cap\mu|\}.
\]
We align the upper left corners of the diagrams. The first-row
inequality of Clausen and Meier
\cite{CM} and Dvir \cite{Dvir} gives
$F_\mu\subseteq G_\mu\subseteq\mathcal F_n$.

The flip on $(S^\lambda)^{\otimes2}$ interchanges the two
factors. Write $g^+(\lambda,\mu)$ and $g^-(\lambda,\mu)$ for
the multiplicities in its two eigenspaces, the symmetric
and exterior squares. A constituent present in both is said
to occur with both signs. For $n\ge10$ put
\[
 E_n=\{(n),(n-1,1),(n-2,2),(1^n)\},\qquad
 \sigma(\lambda)=(-1)^{(n-d(\lambda))/2},
\]
where $d(\lambda)=\max\{i:\lambda_i\ge i\}$ is the Durfee size.
The first three labels in $E_n$ never occur in an exterior
square. The sign representation $(1^n)$ occurs once in the
tensor square of a self-conjugate source, with flip eigenvalue
$\sigma(\lambda)$ \cite[Theorems~5.2 and~6.1]{BB}.
We therefore consider the following multiplicity for each target.
\[
 g_*(\lambda,\mu)=
 \begin{cases}
  \min\{g^+(\lambda,\mu),g^-(\lambda,\mu)\},&\mu\notin E_n,\\
  g(\lambda,\lambda,\mu),&\mu\in E_n .
 \end{cases}
\]
Following Bessenrodt and Bowman \cite[p.~897]{BB}, call
$\lambda$ \emph{doubly optimal} if $g_*(\lambda,\mu)>0$
for every $\mu\vdash n$. Define two failure events by
\[
 \begin{aligned}
 \mathcal D_n&=\{\exists\,\mu\vdash n:\ g_*(\lambda,\mu)=0\},\\
 \mathcal H_n(C)&=\{\exists\,\mu\vdash n:\
                     g_*(\lambda,\mu)<e^{-Cn} f^\mu\}.
 \end{aligned}
\]
Then $\mathcal F_n\subseteq\mathcal D_n\subseteq\mathcal H_n(C)$.
The degree gives a natural upper bound. By character
orthogonality and $|\chi^\mu|\le f^\mu$ we have
$g_*(\lambda,\mu)\le g(\lambda,\lambda,\mu)\le f^\mu$.

All logarithms are natural. Set
\[
 N=\sqrt n,\quad t=\frac{\pi}{\sqrt{24}},\quad
 c=\frac1{8t},\quad D=cN\log n,\quad
 Z=\sqrt{nD},\quad P=\frac ZN=\sqrt D.
\]
For $1\le j\le n$ let $R_{n,j}$ be the partition of $n$ into
$j$ parts differing by at most one. Put $j_n=\lfloor n/Z\rfloor$
and $\nu_n=R_{n,j_n}$ for large $n$.

\begin{theorem}\label{thm:main}
For every sufficiently large fixed $C$ and each of the events
\[
 F_{\nu_n},\quad G_{\nu_n},\quad\mathcal F_n,\quad
 \mathcal D_n,\quad\mathcal H_n(C),
\]
denoted in turn by $\mathcal A_n$, we have for each $\xi=\pm1$
\[
 -\log\mathbb P_n(\mathcal A_n)
 \sim -\log\mathbb P_n(\mathcal A_n\mid\sigma(\lambda)=\xi)
 \sim 4tP =\sqrt{\pi/\sqrt6}\, n^{1/4}\sqrt{\log n}.
\]
\end{theorem}

Conjecture~10.3 of Bessenrodt and Bowman
\cite[p.~897]{BB} concerns the existence of optimal squares
in every degree $n\ge10$. Theorems~1.1 and~1.2 of
\cite{Simultaneous} give a doubly optimal source in every
such degree and determine the leading term of the logarithm
of their number for either position of the sign. That term
is $\pi\sqrt{n/6}$, the same as for all self-conjugate
partitions, leaving the relative density undetermined.
Theorem~\ref{thm:main} gives this density and the rate of
convergence.

\begin{corollary}\label{cor:count}
For $\xi=\pm1$ let $A_\xi(n)$ count the doubly optimal
partitions with $\sigma(\lambda)=\xi$. Then
\[
 A_\xi(n)=\frac{\operatorname{sc}(n)}2
             \left(1-\exp\{-(4t+o(1))P\}\right).
\]
\end{corollary}

For $j\sim\gamma n/Z$ with fixed $\gamma>0$, the coefficient of
$P$ in the negative logarithm of the probability of missing
$R_{n,j}$ is $2t(\gamma+\gamma^{-1})$. Its unique minimum
occurs at $\gamma=1$. Theorem~\ref{thm:ppv-rectangle} gives
rates for missing at least one or missing all members of a
family of targets, also in either square separately.

The equality of the leading rates for $G_{\nu_n}$ and
$\mathcal F_n$ conceals a difference in probabilities.
Put $u=\log n$ and $j=n/Z$, so that $j_n=\lfloor j\rfloor$.
Theorem~\ref{thm:sharp-rate} evaluates the negative logarithms
up to $O(PN^{-1/20})$. For the loss of $\nu_n$ the answer is
$I(j_n)$, and for failure anywhere it is the minimum of
\[
      I(x)=\frac{2tN}{x}+x\left(1+\log\frac{N}{4tx}\right)
         \qquad(j/4\le x\le4j).
\]
The minimizer is below $j$ by $(1+o(1))j\log u/u$.
In particular
\[
  -\log\mathbb P_n(G_{\nu_n}\mid\mathcal F_n)
      \sim\frac{j(\log u)^2}{4u}\longrightarrow\infty.
\]
Thus the prescribed target is typically present even among
sources that fail to be universal. In the range
$3j/4\le b\le5j/4$, every $b$ maximizing the probability
of missing $R_{n,b}$ is within $O(jN^{-1/40})$ of this
minimizer. Corollary~\ref{cor:ppv-row-count} proves the
same concentration for the number of long rows and columns
of all missing diagrams simultaneously.

Theorem~\ref{thm:conditional} describes the source and all
its missing constituents given $\mathcal F_n$. In conditional
probability, $\lambda_1/Z\to2$, $\lambda_2/Z\to0$, and the
largest distance of a missing diagram from the nearer of
$\nu_n$ and $\nu_n'$ is $o(n)$. Distance counts the cells in
the symmetric difference. For $0<h\le10^{-3}$,
Theorem~\ref{thm:conditional-rate} gives the conditional
probability that some missing diagram has distance at least
$hn$ from both orientations as
\[
             \exp\left[-\left(\frac{2th^2}{4-2h}+o(1)\right)P\right].
\]
The rate is unchanged if we also count either source
deviation of size at least $h$ in the normalized variables.
These conclusions hold as well for failure of double
optimality, or of the multiplicity bound in
Theorem~\ref{thm:main}, with all offending targets taken
together and either position of the sign allowed or prescribed.

\subsection{The proportion of constituents and simultaneous inclusion}

Open Problem~8.6 of Pak, Panova and Vallejo
\cite[\S8.3, p.~16 of the preprint]{PPV} asks whether
$|\Phi(\lambda)|/|\mathcal P_n|\to1$ in probability. Its
complementary proportion is bounded by one and has expectation
equal to the vanishing probability for an independent uniform
target in $\mathcal P_n$. Thus the proportion question is
equivalent to positivity with high probability for this
single random target.

Existing hook estimates already give this conclusion.
Write $\ell(\alpha)=\alpha'_1$ for the number of rows and
$H(\alpha)=\alpha_1+\ell(\alpha)-1$ for the largest hook.
For either random diagram the largest hook is at most
$A\sqrt n\log n$ with probability tending to one, for large
fixed $A$. Indeed, deleting the largest principal hook of a
self-conjugate diagram leaves a self-conjugate diagram.
For an unrestricted partition delete the largest part and
also apply the estimate to the transpose. For either counting
function $f$, the classical estimates
\cite[\S\S4.3 and 5.1]{Wildon} give
$f(n)\sim an^{-b}\exp(h\sqrt n)$ with $a,b,h>0$. Hence the
probability of deleting at least $u$ cells is bounded by
\[
       \sum_{j\ge u}^{n}\frac{f(n-j)}{f(n)}
           =O\bigl(n^{b+1}e^{-hu/(2\sqrt n)}\bigr).
\]
Taking $u$ a sufficiently large multiple of $\sqrt n\log n$
proves the claim.

The product $H(\lambda)^2H(\mu)$ is
$O(n^{3/2}\log^3 n)$ with high probability. This lies in the
range of Nwabuisi \cite[Theorem~1.2]{Nwa}, with the two end
labels trivial. The stronger criterion of Panova
\cite[Theorem~1.4]{Panova} gives
\begin{equation}\label{eq:ppv-hook}
 H(\alpha)H(\beta)H(\gamma)\le2^{-128}m^2
 \quad\Longrightarrow\quad g(\alpha,\beta,\gamma)>0
 \qquad(\alpha,\beta,\gamma\vdash m).
\end{equation}
It covers all targets with $H(\mu)\le 2^{-128}n/(A^2\log^2 n)$
simultaneously for the sources above. Open Problem~8.4 also
requires all the remaining targets, including those with a
row or column of linear length.

The same distinction arises for the two signs. Nwabuisi
\cite[Theorem~5.11]{Nwa} obtained nearly equal multiplicities
in the two squares when both diagrams lie in a common family
of density tending to one among unrestricted partitions. A
hook product estimate for the relative difference
\cite[Theorem~1.1]{Hook} allows some targets with a row of
linear length. Uniformity in the target requires a separate
argument even for a source with all the expected row statistics.
For instance, the trivial character and the sign character
each have multiplicity one and occur in just one eigenspace.

For three independent unrestricted partitions, Nwabuisi
\cite[Theorem~1.1]{Nwa} and Pak and Slonim
\cite[Theorem~1.1]{PS} proved positivity on the Cartesian cube
of a family of density tending to one. Slonim
\cite[Theorem~1.1]{Slonim} obtained a vanishing probability
$\exp\{-(c_D+o(1))\sqrt n\}$ with $c_D=1.17877\ldots$,
again with the same logarithmic rate for a first-row
obstruction. Here the first two labels coincide, the sampling
space is the set of self-conjugate diagrams, and the third label
may be chosen after seeing the source.

OpenAI \cite[Theorem~1.1]{Universal} constructed a universal
partition in every degree except $2,4,9$. Panova
\cite[Theorem~1.1]{Panova} proved universality for all sufficiently
large self-conjugate nonsquares satisfying $\lambda_1\le C d(\lambda)$
for any fixed $C$. The sharp worst-case Durfee threshold is
$\sqrt n-2n^{1/4}+O(1)$ \cite[Theorem~1.1]{Sharp}.
For the uniform self-conjugate law, however, the limit shape
\cite[Theorem~2.4 of the preprint]{DP} gives
\[
       d(\lambda)/N\ \longrightarrow\ \sqrt6\log(2)/\pi,
       \qquad \lambda_1/N\ \longrightarrow\ \infty
\]
in probability. In particular the fixed-$C$ theorem and the
worst-case threshold each apply to a vanishing proportion of
the sampling space.

\subsection{The scale of the obstruction}

Consider adjoining a first row and a first column of the same
length $L$ to a smaller self-conjugate diagram. For the target
$R_{n,j}$ the first row contributes at most $\lceil n/j\rceil$
cells to the intersection. The other rows contribute at most
the area of the first $j-1$ rows of the smaller diagram plus
$j-1$. For $j$ of order $n/Z$, the relevant upper bound for
this area is $(1+o(1))jD$ with high probability. The two costs
balance at
\[
                \min_{y>0}(n/y+yD)=2Z,\qquad y=n/Z.
\]
For a proportion tending to one of the cores, taking
$L=\lceil(2+\epsilon)Z\rceil$ with fixed $\epsilon>0$
excludes $\nu_n$. The cost in the logarithm of the number
of available diagrams is asymptotic to $2tL/N$.

For the converse we must control all targets on the same event.
Consider first a target with a row or column longer than a
large multiple of $Z$. Section~\ref{sec:ppv-long} gives a lower bound of
$e^{-O(n)}f^\mu$ for its ordinary multiplicity. This requires
some care even when the length is $o(n)$. Removing $o(n)$
cells of a diagram can cost more than $O(n)$ in its log degree.
We use column weights to keep the expensive cells in one large
piece and prove that its multiplicity survives two projections.

For the other targets, we show that a smaller multiplicity
forces almost every cell into a long row or a long column.
If there are $A$ such rows and $B$ such columns,
and their lengths are at most $W$ after ignoring a negligible
initial set, then $(A+B)W\ge(1-o(1))n$. This leads to the
same minimum, now in the form
\[
                   W+D(A+B)\ge(2-o(1))Z .
\]
We compare this sum with the area of the first few rows of
the source. The row statistics of Section~\ref{sec:random}
supply many distinct lengths close to $D$. We use them to
remove the longest columns of the source while prescribing
how their positions overlap in the two tensor factors.
When $W$ is small, concentrating the overlap on an initial
segment of columns gives the additional first-row bound
needed in Section~\ref{sec:ppv-support}.

Finally the difference of the two multiplicities is at most
$e^{O(n)}\sqrt{f^\mu}$ by Lemma~\ref{lem:trace-degree}.
This suffices when $\log f^\mu$ grows faster than $n$.
Targets of smaller degree have a row or column of linear
length. Section~\ref{sec:ppv-linear} treats their two signs
directly, using the distinction between the two orientations.
Sections~\ref{sec:ppv-rectangle} and \ref{sec:conditional}
study the dependence on the target and the consequences of
near equality, respectively. For the sharper estimate in
Section~\ref{sec:sharp-rate} we replace the common length
bound near $D$ by the sum of the actual selected arms.
The probability of extending the first hook weights their
joint distribution and gives the second term in $I(x)$.

\subsection{Notation for diagrams and products}

We append zero parts as necessary and use English notation
for Young diagrams. Write $\alpha+\beta$ for componentwise
addition, which takes the union of column multisets, and
$\alpha\cup\beta$ for the sorted union of rows. For modules
on disjoint position sets, $*$ denotes induction of the
exterior tensor product to the symmetric group on their union.
Under the Frobenius characteristic this is ordinary multiplication
of symmetric functions, whereas the tensor product in a fixed
degree corresponds to the internal product. Thus
$c^\xi_{\alpha,\beta}$ is the coefficient of $s_\xi$ in
$s_\alpha s_\beta$ and the multiplicity of $S^\xi$ in
$S^\alpha*S^\beta$. In particular a constituent of the skew
character of $\mu/\xi$ means an $S^\tau$ with
$c^\mu_{\xi,\tau}>0$. Module containments are up to isomorphism.
We use $\gg$ for an inequality up to a positive constant.

\section{The distribution of the long rows}
\label{sec:random}

Keep the notation of Section~\ref{sec:ppv-intro} and write
$\operatorname{sc}(n)$ for the number of self-conjugate partitions.
The diagonal arms $a_i=\lambda_i-i$, $1\le i\le d=d(\lambda)$,
form a strictly decreasing list of nonnegative integers.
Conversely any such list gives a self-conjugate partition, by
taking the same list of legs. Its size is $\sum_i(2a_i+1)$.
Call the first $d$ rows inner. For $a\ge0$ let $X_a$ indicate
that $a$ occurs in the list. Recall that
\[
             \sigma(\lambda)=(-1)^{(n-d)/2}=(-1)^{\sum_i a_i}.
\]

The scale $D$ is determined by the number of long rows.
In the independent model below the expected number of arms
beyond $D$ has order $N\exp(-2tD/N)=n^{1/4}$. By moving the
threshold down slightly we obtain at least this many distinct
lengths with a sufficiently small exceptional probability. Set
\[
 \begin{gathered}
 D_-=(1-1/\sqrt{\log n})D,\qquad
 M_j=\sum_{i\le j}\lambda_i,\qquad
 J_0=\lfloor N^{1/3}\rfloor+1,\\
 \ell_n=\left\lceil\frac N{(\log n)^2}\right\rceil,\qquad
 B_n=\lfloor\log\log n\rfloor,\qquad
 \rho_B=2^{-10}\exp(-4tB-2t).
 \end{gathered}
\]

For fixed $s\ge3$ and absolute constants $c_0,C>0$ to be
chosen, let $\mathcal R_n(s)$ be the event that the following
conditions hold.
\begin{enumerate}
\item We have $d\ge c_0N$. There are at least $c_0N$ disjoint
      pairs of inner rows whose lengths lie in $(d,3N]$ and
      differ by one in each pair. Each of these lengths occurs
      exactly once in $\lambda$.
\item For every real $r\ge2$,
      \begin{equation}\label{eq:random-area}
        \sum_{i:\,\lambda_i\ge rN}\lambda_i
        \le C e^{-2tr/5}n+sZ .
      \end{equation}
\item At least $n^{1/4}$ inner rows have lengths in $[D_-,D]$
      that occur exactly once in $\lambda$.
\item For all integers $1\le a,b\le B_n$, the inner row lengths
      in $[aN,(a+2)N]$ include $b$ consecutive integers.
      For every integer $1\le B\le B_n$, each interval of $\ell_n$
      consecutive integers in $[0,BN]$ contains at least
      $\rho_B\ell_n$ disjoint blocks of five consecutive indices
      on which the indicators are $0,1,0,1,0$.
\end{enumerate}

\begin{proposition}\label{prop:random}
There are absolute constants $c_0,C>0$ such that for every
fixed $s\ge3$,
\begin{equation}\label{eq:random-upper}
 \mathbb P_n(\mathcal R_n(s)^c)
       \le\exp\bigl\{-(8ts/5+o(1))P\bigr\}.
\end{equation}
The probability that any of conditions 1, 3 and 4 fails is
$\exp(-\omega(P))$. On $\mathcal R_n(s)$ we have
$M_{J_0}\le(s+o(1))Z$. For each fixed $a>0$,
\begin{equation}\label{eq:random-prefix-upper}
 \mathbb P_n(M_{J_0}\ge aZ)
       \le\exp\bigl\{-(2ta+o(1))P\bigr\}.
\end{equation}
The probability bounds also hold conditional on either
prescribed value of $\sigma(\lambda)$.
\end{proposition}

\subsection{Conditioning on the size}

For each integer $a\ge0$ put $h_a=2a+1$. Independently include
$a$ with indicator $X_a$ of mean
\[
       p_a=\frac{q^{h_a}}{1+q^{h_a}},\qquad q=e^{-t/N}.
\]
Write $\mathbf P^{(n)}$ and $\mathbf E^{(n)}$ for probability
and expectation in this model. The selected set is finite
almost surely since $\sum_a p_a<\infty$. Put
\[
       S=\sum_{a\ge0}h_a X_a,\qquad
       F=\prod_{a\ge0}(1+q^{h_a}).
\]
Each list of size $n$ has probability $q^n/F$, so conditioning
on $S=n$ gives $\mathbb P_n$.

The asymptotic for $\operatorname{sc}(n)$ is classical
\cite[\S5.1]{Wildon}. We include a proof to obtain the local
probability needed for conditioning at the same time.

\begin{lemma}\label{lem:sc-count}
As $n\to\infty$,
\[
  \mathbf P^{(n)}(S=n)\sim \frac{\sqrt t}{2\sqrt\pi}n^{-3/4},
  \qquad
  \operatorname{sc}(n)\sim
    \frac{\sqrt t}{2\sqrt\pi}n^{-3/4}e^{2t\sqrt n}.
\]
Moreover, for $\xi\in\{-1,1\}$,
\begin{equation}\label{eq:random-sign}
     \mathbb P_n(\sigma(\lambda)=\xi)=\tfrac12+O(e^{-c'N})
\end{equation}
for an absolute $c'>0$.
\end{lemma}
\begin{proof}
Write $p(x)=(1+e^{tx})^{-1}$. For each of
$f(x)=\log(1+e^{-tx}),\,xp(x),\,x^2p(x)(1-p(x))$,
midpoint summation gives
\[
 \sum_{a\ge0}f(h_a/N)=\frac N2\int_0^\infty f(x)\,dx+O(N^{-1}).
\]
Indeed, on intervals of length $2/N$ the integrated linear
term about the midpoint vanishes. The total integrated
remainder is $O(N^{-2}\int_0^\infty |f''(x)|\,dx)$.
The three integrals are $\pi^2/(12t)$, $\pi^2/(12t^2)$ and
$\pi^2/(6t^3)$, by the alternating expansion of the logarithm
and integration by parts. Consequently
\[
 \log F=tN+O(N^{-1}),\qquad
 \mathbf E^{(n)}S=n+O(1),\qquad
 \operatorname{Var}(S)=(2/t)N^3+O(N).
\]
For fixed $v$ the characteristic function of $(S-n)/N^{3/2}$
therefore tends to $e^{-v^2/t}$. Indeed, the sum of the
third absolute moments of the centered summands is bounded by
$2\sum_a h_a^3 e^{-t h_a/N}=O(N^4)$. After normalization the
sum is $O(N^{-1/2})$, while the largest normalized variance is
$O(N^{-1})$. Taylor expansion of the logarithms of the independent
factors therefore gives the stated limit.

For Fourier inversion we also need decay away from zero.
Set $M=\lfloor N\rfloor$. Since $p_a(1-p_a)$ is bounded below
for $a<M$, there is an absolute $b>0$ such that
\[
 |\mathbf E^{(n)}e^{iuS}|
 \le\exp\left(-b\sum_{a=0}^{M-1}\sin^2((2a+1)u/2)\right).
\]
For $0\le u\le\pi/(2M)$ the sum is bounded below by an
absolute positive multiple of $M^3u^2$, using
$\sin x\ge 2x/\pi$ on $[0,\pi/2]$. For $\pi/(2M)\le u\le\pi$
the sum is at least $M/4$, since it equals
\[
                   \frac M2-\frac{\sin(2Mu)}{4\sin u}.
\]
Indeed $\sin u\ge 1/M$ up to $\pi-\pi/(2M)$ and the numerator
of the fraction is nonpositive thereafter, with the endpoint
understood by continuity. The same bounds hold for $|u|$.
In Fourier inversion on $[-\pi,\pi]$ the outer integral is thus
exponentially small in $N$. In the inner integral substitute
$u=v/N^{3/2}$ and use the Gaussian bound to pass to the limit.
This gives
\[
 N^{3/2}\mathbf P^{(n)}(S=n)
     \longrightarrow\frac{1}{2\pi}
            \int_{\mathbb R} e^{-v^2/t}\,dv
     =\frac{\sqrt t}{2\sqrt\pi}.
\]
Multiplying by $Fq^{-n}$ proves the second assertion.

For the sign, put $z_a=(-1)^a e^{iu(2a+1)}$. Then
\[
 \mathbf E^{(n)}\bigl[(-1)^{\sum_a aX_a}e^{iuS}\bigr]
      =\prod_{a\ge0}(1-p_a+p_a z_a).
\]
For every integer $N/5\le a\le N/4$ pair $a$ with $3a+1$.
The pairs are disjoint, and $z_{3a+1}=-z_a^3$. At least one of
the two phases has distance at least $1/2$ from $1$, since
$2\le3|1-z_a|+|1+z_a^3|$. For both indices $j$ of the pair,
$p_j(1-p_j)$ is bounded below by an absolute positive constant. The identity
$|1-p+pz|^2=1-p(1-p)|1-z|^2$ for $|z|=1$ shows that the
product is $e^{-\Omega(N)}$ in modulus, uniformly in $u$.
Fourier inversion at $S=n$ and division by
$\mathbf P^{(n)}(S=n)$ give \eqref{eq:random-sign}.
\end{proof}

\subsection{Isolated arms and upper tails}

We record a bound that will also be used at a smaller size
$m\sim n$, $m\le n$. In the model $\mathbf P^{(m)}$ define
\[
               T_x=\sum_{a\ge x-N}(a+N)X_a,\qquad x\ge2N .
\]
Conditional on size $m$, every row of length at least $x$ is
inner, and $\lambda_i=a_i+i\le a_i+N$ there. Thus $T_x$ bounds
the sum of these row lengths. For fixed $0<u<2t$ we have
\begin{equation}\label{eq:arm-tail}
 \log\mathbf E^{(m)} e^{uT_x/N}
 \le e^u\sum_{a\ge x-N}e^{-(2t-u)a/N}
 \le C_u N e^{-(2t-u)x/N}.
\end{equation}
Here we used independence, $\log(1+y)\le y$ for $y\ge0$,
and $\mathbf E^{(m)}X_a\le e^{-2ta/N}$ since $\sqrt m\le N$.

\begin{lemma}\label{lem:ppv-arm-windows}
Condition 4 in the definition of $\mathcal R_n(s)$ holds
outside an event of $\mathbb P_n$-probability $\exp(-\omega(P))$.
\end{lemma}
\begin{proof}
First fix $1\le B\le B_n$ and an interval of $\ell_n$ consecutive
arm indices in $[0,BN]$. In the independent model
$\mathbf P^{(n)}$, divide it into $\lfloor\ell_n/5\rfloor$
disjoint blocks of five, ignoring a final remainder. Each
block has probability at least $2^{-5}e^{-4tB-2t}=32\rho_B$
of exhibiting $0,1,0,1,0$. Indeed the two required successes
have probabilities at least $\tfrac12e^{-2tB-t}$ each and
every required absence has probability at least $1/2$.
The expected count is at least $4\rho_B\ell_n$ for large $n$.
The Chernoff bound gives exceptional probability
$\exp(-\Omega(\rho_B\ell_n))$ for the required count.
There are $O(NB_n^2)$ intervals over all $B$. Their combined
exceptional probability, even after conditioning by
Lemma~\ref{lem:sc-count}, is at most
\[
          \exp\bigl(-\Omega(N/(\log n)^{2+4t})\bigr)
            =\exp(-\omega(P)).
\]

For integers $1\le a,b\le B_n$, use disjoint blocks of $2b+1$
indices in $[aN,(a+1)N]$. Each has probability at least
$2^{-(2b+1)}e^{-b(2t(a+1)+t)}$ of exhibiting the alternating
pattern $0,1,0,\ldots,1,0$. Thus the expected count is at least
$N\exp(-O((\log\log n)^2))=n^{1/2-o(1)}$, uniformly in $a,b$.
By independence the probability of no such block is at most
the exponential of the negative expected count. The union
bound and conditioning again cost only $O(\log n)$ in the
logarithm. A successful block gives consecutive arm entries
differing by two and hence consecutive inner row lengths,
all in $[aN,(a+2)N]$ since $d\le N$ on conditioning.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:random}]
Lemma~\ref{lem:sc-count} shows that conditioning costs a factor
$O(n^{3/4})$ in probability. Work first with the independent
indicators. Divide the integers in $[N,2N]$ into disjoint blocks
of five consecutive integers, discarding the final remainder.
In each block the pattern $0,1,0,1,0$ has probability bounded
below by an absolute positive constant. The blocks are
independent, so for some absolute $c_0>0$ at least $c_0 N$
blocks exhibit this pattern, except with probability
$\exp(-\Omega(N))$ by the Chernoff bound.

In the decreasing list of arms, each such block gives adjacent
arms differing by two. The corresponding rows differ by one.
Each selected arm has both neighbors in the integer lattice
absent, so its row length differs from the lengths of the
adjacent inner rows. The selected arms are positive, and the
last inner row, if selected, has length greater than $d$,
whereas every outer row has length at most $d$. This gives
uniqueness. On conditioning, $d\le N$ and $N\le a_i\le 2N$
give $d<\lambda_i\le 3N$ for these rows.

Next divide the integers in $[D_-,D_-+N]$ into disjoint blocks
of three. The pattern $0,1,0$ has probability at least a
constant times
\[
              e^{-2tD_-/N}=n^{-1/4}\exp(\sqrt{\log n}/4).
\]
The expected number of successes is at least a positive
multiple of $n^{1/4}\exp(\sqrt{\log n}/4)$, which is
$\omega(P)$. Again by the Chernoff bound, the probability of
fewer than $n^{1/4}$ successes is $\exp(-\omega(P))$. The corresponding
lengths are unique by the same argument, and on conditioning
they lie between $D_-$ and $D_-+2N\le D$ eventually. Both
exceptional probabilities remain $\exp(-\omega(P))$ after
conditioning. Together with Lemma~\ref{lem:ppv-arm-windows}
this proves the assertions on conditions 1, 3 and 4.

For the area bound take $m=n$, $u=8t/5$ and $x=rN$
in \eqref{eq:arm-tail}. Choosing $C\ge C_u/u$ gives
\[
 \mathbf P^{(n)}\bigl(T_{rN}>C e^{-2tr/5}n+sZ\bigr)
            \le e^{-usP}.
\]
After conditioning it suffices to test $r=j/N$ for integers
$2N\le j\le n$. Indeed the sum in \eqref{eq:random-area} is
unchanged on rounding $rN$ up to the next integer, and the
right side can only decrease. The conditioning and union bound
cost $O(\log n)=o(P)$ in the logarithm. This proves
\eqref{eq:random-upper}.

Take $x=AN\log n$ with $A>0$ fixed. Since
$J_0x=O_A(N^{4/3}\log n)=o(Z)$, \eqref{eq:random-area}
with $r=x/N$ gives $M_{J_0}\le(s+o(1))Z$ for sufficiently
large $A$. For the probability estimate fix $0<u<2t$ and take
$A>1/(2t-u)$. Then the upper bound in \eqref{eq:arm-tail}
with $m=n$ is $o(1)$. On conditioning we have
$M_{J_0}\le J_0x+T_x$, so
\[
 \mathbb P_n(M_{J_0}\ge aZ)
 \le O(n^{3/4})\exp\bigl(-u(aZ-J_0x)/N+o(1)\bigr).
\]
Divide the logarithm by $P$ and let $n$ tend to infinity,
then $u$ increase to $2t$. This gives
\eqref{eq:random-prefix-upper}. Conditioning on either value
of $\sigma(\lambda)$ costs only a bounded factor by
\eqref{eq:random-sign}.
\end{proof}

\section{The first-row obstruction and the lower bound}
\label{sec:random-lower}

Panova \cite[proof of Theorem~1.5]{Panova} extends the first
principal hook of a square to obtain a missing constituent
with nearly equal rows. We use a random self-conjugate core
and control the area of its first $j_n$ rows.

\begin{proposition}\label{prop:random-lower}
For every fixed $0<\epsilon<1/10$ and either $\xi\in\{-1,1\}$,
\[
 \mathbb P_n\bigl(F_{\nu_n},\ \sigma(\lambda)=\xi\bigr)
     \ge \exp\bigl\{-(4t+2t\epsilon+o(1))P\bigr\}.
\]
\end{proposition}
\begin{proof}
Put
\[
 L=\lceil(2+\epsilon)Z\rceil,\qquad
 m=n-(2L-1),\qquad j=\lfloor n/Z\rfloor .
\]
We have $m\sim n$ and $j\to\infty$. Let $\theta$ have law
$\mathbb P_m$. We claim that with probability tending to one,
\begin{equation}\label{eq:random-prefix}
               \sum_{i=1}^{j}\theta_i\le(1+\epsilon/8)Z .
\end{equation}
Indeed take $x=(1+\epsilon/16)D$ and $u=t\epsilon/16$.
The bound on the right of \eqref{eq:arm-tail} is
\[
 O_\epsilon\!\left(N n^{-(1-\epsilon/32)(1+\epsilon/16)/4}\right)
      =o(P).
\]
Thus the probability that $T_x>\epsilon Z/16$ is at most
$\exp(-u\epsilon P/16+o(P))$, still tending to zero after
conditioning on size $m$. The other rows contribute at most
$jx\le(1+\epsilon/16)Z$ to the sum, proving
\eqref{eq:random-prefix}.

For each such $\theta$, the number $L-1$ is strictly greater
than its largest arm. Prepend it to the arm list, adding a
principal hook of size $2L-1$. This gives distinct self-conjugate
partitions $\lambda$ of $n$ with $\lambda_1=L$ and
$\lambda_i=1+\theta_{i-1}$ for $2\le i\le L$, padding
$\theta$ by zeros. For every such $\lambda$ use the same
$\mu=\nu_n=R_{n,j}$. Then
\[
 |\lambda\cap\mu|
 \le \lceil n/j\rceil+j-1+\sum_{i=1}^{j-1}\theta_i
 \le (2+\epsilon/8+o(1))Z<L.
\]
Here $n/j\sim Z$ and $j=o(Z)$. The first-row inequality of
Dvir and Clausen--Meier, in the form
\cite[(9.1)]{Panova}, excludes $\mu$. Indeed, if
$g(\lambda,\lambda,\mu)>0$, then $S^\lambda$ occurs in
$S^\lambda\otimes S^\mu$. Restriction to $\mathfrak S_L$
would give a fixed vector by branching. The two restricted
factors would therefore have a common irreducible constituent
by self-duality. Its diagram of size $L$ would lie in both
$\lambda$ and $\mu$, a contradiction.

The new arm multiplies the sign by $(-1)^{L-1}$. By
\eqref{eq:random-sign} at size $m$, a proportion $1/2+o(1)$
of all cores satisfy both \eqref{eq:random-prefix} and
$\sigma(\theta)=(-1)^{L-1}\xi$. Consequently the probability
in question is at least
$(1/2+o(1))\operatorname{sc}(m)/\operatorname{sc}(n)$.
By Lemma~\ref{lem:sc-count} its logarithm is bounded below by
\[
 \begin{aligned}
       2t(\sqrt m-\sqrt n)-\log2+o(1)
       &=-\frac{2t(2L-1)}{\sqrt n+\sqrt m}-\log2+o(1)\\
       &=-(4t+2t\epsilon+o(1))P .
 \end{aligned}
\]
This proves the proposition.
\end{proof}

\section{Targets with a row or column of linear length}
\label{sec:ppv-linear}

In this section $d=d(\lambda)$. We use information about
the distinct parts of the source. The Durfee size is of order $N$,
whereas the largest part may be much larger. We first specify
precisely what is needed of the rows between them.

\begin{proposition}\label{prop:ppv-linear}
Suppose $\lambda=\lambda'\vdash n$ varies along a sequence
satisfying the following conditions, with fixed positive
constants $c_0,C_0,C,c_1,r_0$.
\begin{enumerate}
\item There are at least $c_0N$ disjoint pairs of inner rows
of distinct lengths in $(d,C_0N]$, differing by one within
each pair. All the lengths in these pairs are distinct.
\item For all integers $r\ge r_0$,
\[
       \sum_{\lambda_i\ge rN}\lambda_i
                    \le Ce^{-c_1r}n+o(n)
\]
with the error uniform in $r$.
\item For every fixed integer $a>C_0+2$ and every fixed positive integer $b$,
eventually there is a run of $b$ consecutive lengths among
inner rows of lengths in $[aN,(a+2)N]$.
\end{enumerate}
For any fixed $x>0$, eventually every $\mu\vdash n$ with
$\max(\mu_1,\mu'_1)\ge xn$, except
\[
             (n),\quad(n-1,1),\quad(n-2,2),\quad(1^n),
\]
occurs in the square of $S^\lambda$ with both flip signs.
\end{proposition}

These hypotheses hold along every sequence in $\mathcal R_n(s)$
for fixed $s\ge3$, taking $C_0=3$. For the last one use
condition 4 and $B_n\to\infty$.

\subsection{Preparations for the two orientations}

We recall the following facts in the column realization of
Specht modules. A column of height $h$ alternates the letters
from $1$ to $h$, and a pair of words has output $a+b-1$ at
a position carrying $a,b$.

\begin{enumerate}
\item For groups of columns with disjoint ordered intervals
of allowed outputs, the local projected squares induce into
the full square, preserving the flip
\cite[Lemma~2.1]{Simultaneous}. Here and below one takes
equivariant lifts of the local images. On a fixed placement
of the groups the embedding uses ordinary concatenation of
these lifts.
Columns of height $h$ supply a trivial factor of their total
size at constant output $h$, by reversing the order of letters
in each column. Thus by Young's rule a diagram of size $m$
whose columns of each one height have total size at most $m/j$
supplies every label with at most $j$ rows. Indeed every such
label dominates the list of group sizes.
\item For column unions in the source and componentwise sums
in the target, the highest weight multiplication in
\cite[Lemma~2.2]{Simultaneous} produces a copy of the required
label in the span of position translates of the concatenated
local copies. Fixed flip signs multiply. The support and sign
statements hold for row unions in both sources as well, since
transposing both sources twists both factors by sign.
\item Suppose we have sets of top and bottom columns in the
self-conjugate diagram $\lambda$. The top includes the first
$i$ columns and all bottom heights are at most $i$. Suppose
a copy of $S^\nu$ is obtained in the span of translates of
concatenations in which the top positions carry the trivial
representation and the bottom positions carry no trivial
representation. Then $S^{\nu'}$ occurs with both signs.
\end{enumerate}

For the last assertion we give the argument from
\cite[Lemma~3.1]{Simultaneous} to clarify its use with
multiplication as well as induction. Let $J$ be a unitary
intertwiner from $S^\lambda$ to its sign twist, and apply
$1\otimes J$ to this span. Its image is orthogonal to its
flip.
Indeed fix a placement on either side and expand the lifts
into pairs of column alternations. For a nonzero pairing each
first-layer column on the left meets each original second-layer
column on the right in at most one position, since a common
transposition would act by opposite signs. This zero-one
intersection matrix with margins $\lambda,\lambda$ is the
Ferrers matrix. In its first $a$ rows the sum is
$\sum_j\min(a,\lambda_j)$, forcing equality in each column.
Every left bottom position must therefore be a right top
position. For such placements restrict to permutations of
the left bottom set. The right representation is trivial
before the common sign twist, while the left one has no
trivial constituent. This proves orthogonality. Consequently
both flip projections are injective on the twisted span.

Suppose now that Proposition~\ref{prop:ppv-linear} fails along
a subsequence. Put $\nu=\mu$ for a long first row and
$\nu=\mu'$ for a long first column, so that $\nu_1\ge xn$.
We may pass to a further subsequence with a fixed choice of
orientation, an integer $j\ge1$ and $\Delta>0$ such that
\[
                      \nu_j-\nu_{j+1}\ge\Delta n .
\]
Indeed take $J>2/x$ and use $\nu_{J+1}\le n/(J+1)$.
Any total of at most $\Delta n/2$ cells may be subtracted
in rectangles of height $j$, retaining a gap of linear size.

We record three useful consequences of the source hypotheses.
First the total length of the first $\lfloor zN\rfloor$ rows
can be made an arbitrarily small fraction of $n$ by choosing
$z$ sufficiently small. For any fixed $r\ge r_0$ it is at most
$(zr+Ce^{-c_1r})n+o(n)$. Second, for any such fixed $z>0$,
the first $\lfloor zN\rfloor$ rows eventually contain a run
of any prescribed fixed length. Take $a>2/z+C_0+2$ in the
third hypothesis. Third, deleting the same inner indices
on both axes leaves a self-conjugate diagram.
If fewer than $c_0N/2$ inner indices are deleted, the
Durfee size stays at least $c_0N/2$ and some distinct inner
lengths survive, each shortened by the same amount.
Whenever the new width is $O(N)$, the square of the
remaining source is universal by \cite[Theorem~1.1]{Panova}.

Choose $0<z<c_0/8$ so small that $4z(1+C_0)<\Delta/4$.
In the next two constructions put
$t_0=j\lfloor zN/j\rfloor$. We will enlarge a prescribed set
of fewer than $zN/4$ inner indices to exactly $t_0$
inner indices by using the distinct paired lengths of the
first hypothesis. The added indices can enforce any given
sum of lengths modulo $j$. Indeed reserve $j-1$ untouched
pairs, take one member of each, and complete to the required
cardinality with other available indices. The $j$ possible
increments $0,\ldots,j-1$ are then obtained by changing
members of the reserved pairs.

\subsection{A long first row}

Let $\nu=\mu$. Choose a sufficiently large fixed integer $a$.
In a run of $j+2$ consecutive lengths in $[aN,(a+2)N]$
choose $u,u-1,u-2$ with $u\equiv1\pmod j$. Let $F_0$ index
all rows of length at least $(u-2)/2$. For large $a$ these
are inner, and by the tail estimate we can require
\[
          |F_0|<zN/4,\qquad
          \sum_{i\in F_0}\lambda_i< zc_0 n/(100j).
\]
Take $F\supset F_0$ of size $t_0$ with sum divisible by $j$,
as above. Among the three chosen lengths designate one row
of each length. Remove all other rows in $F$ as a block
$\sigma$. Write $D_0=3u-3$, so $|\sigma|$ is divisible by $j$.

In the remaining source the top three rows have lengths
$u,u-1,u-2$, more than twice the width below them. Separate
these rows and then remove the columns indexed by $F$.
Let $\pi$ be the diagram formed by those columns. Their
heights are $\lambda_i-t_0$, $i\in F$, so that
$|\pi|=\sum_{i\in F}\lambda_i-t_0^2$ is divisible by $j$.
What remains is the self-conjugate diagram $\kappa$ of
width at most $(u-2)/2$, with universal square.

The square of $S^\sigma$ supplies the rectangle of height
$j$ and size $|\sigma|$, and likewise for $\pi$. In fact
each size is at least $zc_0n/4$, by counting the added rows
or columns. For each equal length the contributed area is at
most $zc_0n/(100j)+C_0N$, since the added lengths are distinct.
Apply the first observation above, transposing $\sigma$.
The total size of the rectangles is below $\Delta n/2$.
Subtract them componentwise from $\mu$ to give $\xi$.

The separation of the three rows gives the induction of
$Y_{u,3}$ with the square of the source below them, with
the product flip, as in \cite[proof of Proposition~12.1]{Simultaneous}. Here $Y_{u,3}$ is the cyclic module
generated by two polytabloids of shape $(u,u-1,u-2)$ with
opposite orders in each row. Indeed in the projection of
\cite[Lemma~2.3]{Simultaneous} the two original column
indices on the upper set have sum at least $u-1$, and on the
remaining set their sum is less than $u-2$. The sum over
any surviving common upper set is fixed. Hence only the
original set survives, leaving the upper pair and arbitrary
lower polytabloids on disjoint sets.

If $\xi$ has at least three rows use $\rho=(D_0-2,1,1)$.
Otherwise $\xi$ has two rows with second part at least three,
since $\mu$ avoids the exceptions and the gap remains linear.
Use $\rho=(D_0-3,3)$ in this case. In either case
$\rho\subseteq\xi$ and both signs of $\rho$ occur in $Y_{u,3}$
by \cite[Proposition~4.1]{Simultaneous}. Let $\tau$ be any
constituent of $\xi/\rho$. It occurs in the square of
$S^\kappa$. Add the rectangle for $\pi$ to $\tau$ by highest
weight multiplication. The Littlewood--Richardson coefficient
$c^\xi_{\rho,\tau}$ stays positive upon adding the same rectangle
to $\xi$ and $\tau$, by the semigroup property. Induction with
the upper block therefore gives both signs after this addition.
Finally add the rectangle for $\sigma$ by multiplication,
giving both signs of $\mu$.

\subsection{A gap after several rows of the transpose}

Let $\nu=\mu'$ and $j\ge2$. Choose a fixed $y>0$ so small
that $i=\lfloor yN\rfloor<zN/4$ and the first $i$ columns
have total size $T<zc_0 n/(100j)$. Use them as the top group.
The run condition supplies at least $2j+1$ distinct inner lengths
among the first $i$ indices. Thus there are at least $2j$
distinct positive column heights at most $i$, since each strict
decrease $\lambda_a>\lambda_{a+1}$ gives a column of height $a$.
Choose one column of each of $2j$ such heights. From each of
two sets of $j$ columns choose a nonempty subset with total
height divisible by $j$, by considering partial sums modulo
$j$. Together the two subsets make the bottom group of size
$R_0=O(N)$, divisible by $j$.

Complete the top indices to a set $F$ of $t_0$ inner indices
with sum of heights $A$ divisible by $j$. The added columns
are called auxiliary. We may require all their heights to be
strictly below the smallest top height, by avoiding its value
among the distinct available lengths. All are higher than the
bottom group. Let $\sigma$ consist of $F$ and the bottom columns.
After removing $\sigma$ remove the rows indexed by $F$ as
a partition $\pi$. Every original row indexed by a bottom column has already disappeared, since its length was at
most $i$. The result is therefore the symmetric deletion of
the indices of $\sigma$. It equals the symmetric deletion of
$F$ alone, because every bottom cell lies in one of the first
$i$ rows. Its width is at most $\lambda_{i+1}\le n/(i+1)=O(N)$.
Hence the remaining $\kappa$ has universal square. We have
\[
       |\sigma|=A+R_0,\qquad |\pi|=A-t_0^2-R_0,
\]
both divisible by $j$. Again the total is below $\Delta n/2$.
The rows of $\pi$ from auxiliary indices have distinct lengths,
each reduced by exactly $t_0$. All the others together have
area at most $T$. The same estimates as for the long first row
therefore give the rectangle of height $j$ in the square of
$S^\pi$.

In the square of $S^\sigma$ use constant outputs at each
height. By the separation of output intervals we may induce
the following three factors.
\begin{enumerate}
 \item the trivial representation on the top group,
 \item the standard representation of shape $(R_0-1,1)$ on
 the bottom group, available by Young's rule since at least
 two heights occur,
 \item any label on the auxiliary positions with at most $j$
 rows, by the distinct heights and the size lower bound.
\end{enumerate}

These yield the rectangle of height $j$ and size $|\sigma|$.
Indeed their first two factors give
$(T+R_0-1,1)$ by Pieri's rule. It fits in the rectangle since
$j\ge2$, $|\sigma|\ge zc_0n/4$, and $T+R_0<zc_0n/(4j)$.
Any constituent of the remaining skew shape has at most $j$
rows. Subtract both rectangles from $\nu$, take the resulting
label in the square of $S^\kappa$, and restore the row block
$\pi$ and then the column block $\sigma$ by multiplication.
The resulting copy of $S^\nu$ has the prescribed placements
in its spanning construction. The orthogonality argument gives
both signs of $\mu$.

\subsection{A gap after the first row of the transpose}

Finally let $\nu=\mu'$ and $j=1$. We need to use the bottom
group with a target that may have only one cell below the
first row. We obtain an induction here by protecting a range
of small outputs.

Choose $i=\lfloor yN\rfloor$ for a sufficiently small fixed
$y>0$, so $2i<c_0N/2$ and twice the area of the first $2i$
columns is less than $\Delta n/2$. Use the following groups.
\begin{enumerate}
\item the top consists of the first $2i$ columns together
with all columns of height in $(i,2i]$, of total size $T$,
\item the bottom consists of the columns of height at most
$i$, of total size $R_0$,
\item the middle consists of the remaining columns.
\end{enumerate}
As above, at least two distinct bottom heights occur.
Write $\beta$ for the middle diagram. It has
$m=\lambda_{2i+1}-2i$ columns, each of height greater than
$2i$. Its first $2i$ rows have length $m$, and deleting
them leaves the self-conjugate $\kappa$ obtained by symmetric
deletion of the first $2i$ indices. Thus $\kappa$ has universal
square, since its width $m$ is $O(N)$.
In particular
\[
            T+R_0+2im=2\sum_{b\le2i}\lambda_b-(2i)^2
                      <\Delta n/2 .
\]

The middle square projected onto outputs strictly greater
than $i$ contains every label $\tau+(2im)$ with
$\tau\vdash|\kappa|$. To see this, use the duality of
\cite[\S2.2]{Simultaneous}. The dual of the image is the
span of pairs of column alternations for $\beta'$ in which
the two column indices at each position have sum at least
$i+2$. Indeed the line of a tabloid coordinate restricted to
$S^\beta$, after twisting by sign, becomes the alternating
line on its equal-letter sets. This follows from Young's rule,
and the two sign twists cancel. In $\beta'$ there are $2i$
initial columns of height $m$. Pair the first $i$ with the
next $i$ of the other layer and conversely, and pair the
remaining diagrams $\kappa'$ with each other. These pairs
satisfy the required inequality. Exchanging blocks of equal
columns in the second tableau preserves its row tabloid and
its column group. Hence the span contains the translates of
concatenations of the two unrestricted rectangular squares
and the square of $S^{\kappa'}$. Use the trivial label in
each rectangle and $\tau$ in the core, and apply highest
weight multiplication to obtain the claim.

The bottom supplies $(R_0-1,1)$ at outputs at most $i$.
Subtract $T+2im$ from the first part of $\nu$ to obtain
$\xi$. Since $\nu$ has at least two rows and the first gap
was at least $\Delta n$, the bottom label fits in $\xi$.
Choose a constituent $\tau$ of the skew remainder. Adding
$2im$ to the first rows of $\xi$ and $\tau$ preserves the
positive Littlewood--Richardson coefficient. The separation
of the bottom and middle output intervals now gives the
label $\nu-(T)$ in their column union. Restore the top
columns with the trivial label by multiplication. The same
orthogonality argument gives both signs of $\mu$, completing
the proof of Proposition~\ref{prop:ppv-linear}.
\hfill$\square$

\section{Multiplicity bounds for targets with a long side}
\label{sec:ppv-long}

We now estimate ordinary multiplicities. First we treat a
longest side $w$ between a large multiple of $Z$ and $o(n)$.
We allow the two layers of the source to be truncated at
different heights. This permits an exact match of areas
while separating the columns and rows affected by the two
truncations. Write $d=d(\lambda)$.

\subsection{Truncation and separation of the two layers}

Here is the precise consequence of the two truncations from
\cite[\S3]{Sharp} that we use. For integers $R,S>d$ define
\[
\begin{gathered}
 \theta=\lambda\cap(R^S),\qquad
 k=\#\{i:\lambda_i>S\},\qquad
 l=\#\{i:\lambda_i>R\},\\
 E=\sum_i(\lambda_i-R)_++\sum_i(\lambda_i-S)_+
      =n-|\theta|.
\end{gathered}
\]
The two removed regions are disjoint by the Durfee condition.
Use two layers of $\theta$. Split the columns in each layer
into the same number of groups, with equal areas for
corresponding groups. Require that in each group at most one
layer uses any of the first $k$ columns. Sort each group to
give a pair of diagrams. In every such pair split the rows
into corresponding parts of equal area, so that in each part
at most one layer uses any of the first $l$ rows of its group
diagram. Let $(\alpha_i,\beta_i)$ be the resulting pairs of
partitions of the row lengths. Then
\begin{equation}\label{eq:ppv-long-split}
 \left[g(\alpha_i,\beta_i,\xi_i)>0\ \text{for every }i\right]
 \quad\Longrightarrow\quad
 (S^\lambda)^{\otimes2}\supseteq S^{(E)}*S^{\sum_i\xi_i}.
\end{equation}
The degree zero factor, if present, is omitted.

To see this, realize a Specht module by alternating the
initial letters $1,\ldots,h$ on every column of height $h$.
Write $\mathcal C_k$ for the span of paired products of these
alternations in which the union of the first $k$ columns
of one layer is disjoint from the corresponding union in
the other.
Let $P_l$ retain only word pairs with no position carrying two
letters at most $l$. The double truncation \cite[(3.1)]{Sharp}
gives the induction of $S^{(E)}$ with
$P_l\mathcal C_k(\theta,\theta)$ inside the original square.
The column groups respect $\mathcal C_k$. Within each group
of shapes $\alpha,\beta$ the image
$P_l(S^\alpha\otimes S^\beta)$ has the support of
$\mathcal C_l(\alpha',\beta')$ by \cite[Lemma~3.3]{Sharp}.
The row parts give column groups in these transposes respecting
$\mathcal C_l$, and transposing both source labels preserves
each Kronecker coefficient. The addition rule
\cite[Lemma~3.5]{Sharp} with no forbidden letters first adds
the labels within each group. Assign equal columns to their
recorded indices. The same rule with $P_l$ then adds the
group labels, since every lift still separates the first
$k$ columns. This proves \eqref{eq:ppv-long-split}.

\subsection{Multiplicity for a sublinear longest side}

\begin{proposition}\label{prop:ppv-sublinear}
Fix $0<c_0\le1$ and $C_0,c_1,C,r_0,s>0$. Suppose
$\lambda=\lambda'\vdash n$ has Durfee size $d\ge c_0N$,
at least $c_0N$ distinct inner row lengths in $[d,C_0N]$, and
\begin{equation}\label{eq:ppv-sub-tail}
 \sum_{i:\,\lambda_i\ge rN}\lambda_i\le Ce^{-c_1r}n+sZ
                   \qquad(r\ge r_0,\ r\text{ integral}).
\end{equation}
Let $\mu\vdash n$, $w=\max(\mu_1,\mu'_1)$ and $x=w/n$.
Along any sequence with $w\ge4000(1+s)Z$ and $x\to0$ we have
\[
     \log g(\lambda,\lambda,\mu)
       \ge (1-O(x^{1/8}))\log f^\mu-O(n).
\]
The constants depend only on the fixed parameters.
\end{proposition}

We keep one of the six pieces in \eqref{eq:ppv-long-split}
large. Its contribution depends on the dimension of its target.
Deleting $o(n)$ cells indiscriminately could lose a substantial
part of $\log f^\mu$ when this logarithm grows slowly compared
with $n\log n$. We will choose the columns to delete by the
total weight of their cells.

\paragraph{Two dimension estimates.}
For $\rho\vdash M$, $M\le n$, define
\[
     F_n(\rho)=\sum_{(i,j)\in\rho}\log\frac{n+1}{i+j}.
\]
These weights are nonnegative, and
\begin{equation}\label{eq:ppv-sub-weight}
                  F_n(\rho)=\log f^\rho+O(n).
\end{equation}
Indeed, write $a=\rho_i-j+1$, $b=\rho'_j-i+1$ and
$h_{ij}=a+b-1$. Then
\[
  \frac{h_{ij}}{i+j}\le\frac{\rho_i}{j}\frac{\rho'_j}{i},
  \qquad
  \frac{i+j}{h_{ij}}\le 2\frac{\rho_i}{a}\frac{\rho'_j}{b}.
\]
Summing the logarithms of the right sides costs $O(M)$
by $r!\ge(r/e)^r$ in each row and column. The hook formula
and $M\log(n+1)-\log M!=O(n)$ give \eqref{eq:ppv-sub-weight}.

We also use the quantitative estimate in the proof of
\cite[Theorem~1.4, \S4, pp.~12--13]{Panova}. For partitions
$\alpha,\beta,\xi$ of $M$ it gives
\begin{equation}\label{eq:ppv-sub-hook}
 H(\alpha)H(\beta)H(\xi)\le2^{-128}M^2
 \quad\Longrightarrow\quad
 g(\alpha,\beta,\xi)\ge e^{-M}\frac{f^\alpha f^\beta f^\xi}{M!}.
\end{equation}
In fact the factor there is at least $\exp(-2^{-33}M)/2$.

We record a consequence that will be used for several
different subdiagrams of the same source.

\begin{lemma}\label{lem:ppv-source-degree}
Suppose $\lambda=\lambda'\vdash n$ satisfies
\eqref{eq:ppv-sub-tail}. For any $\alpha,\beta\subseteq\lambda$
of the same size $M\ge n/2$,
\[
        \frac{f^\alpha f^\beta}{M!}\ge e^{-O(n)} .
\]
In particular $g(\alpha,\beta,\xi)\ge e^{-O(n)}f^\xi$ whenever
the hook hypothesis of \eqref{eq:ppv-sub-hook} holds. The
constants are uniform over the subdiagrams and depend only
on the parameters of \eqref{eq:ppv-sub-tail}.
\end{lemma}
\begin{proof}
Put $\log^+y=\max(0,\log y)$. Since $Z\log n=o(n)$,
\[
 \sum_i\lambda_i\log^+(\lambda_i/N)
 =\int_1^N\sum_{i:\,\lambda_i\ge vN}\lambda_i\,\frac{dv}{v}
 \le O(n)+sZ\log N=O(n).
\]
Use the trivial bound below $r_0+1$ and the tail estimate at
$\lfloor v\rfloor$ thereafter. The same upper bound holds
for the rows and columns of $\alpha$ and $\beta$, since
$\lambda$ is self-conjugate. For a cell of $\alpha$,
\[
 h_{ij}(\alpha)\le2N\max(1,\alpha_i/N)\max(1,\alpha'_j/N).
\]
Thus the hook products of both shapes are at most
$N^M e^{O(n)}$. The hook formula gives
$f^\alpha f^\beta/M!\ge e^{-O(n)}M!/n^M\ge e^{-O(n)}$.
\end{proof}

\paragraph{Retaining multiplicity through the projections.}
In \eqref{eq:ppv-long-split} suppose all the indicated
coefficients are positive and one of them is $b$. Then the
induced module on the right occurs at least $b$ times.
Here are the details for the two uses of addition.

In the notation of \cite[Lemma~3.5]{Sharp}, let a local image
$P_l(S^\alpha\otimes S^\beta)$ contain $b$ copies of
$S^\xi$. Lift their direct sum equivariantly to a submodule
on which $P_l$ is injective, using semisimplicity. Pairing
with a third word copy of $S^\xi$ gives a $b$-dimensional
space of simultaneous position invariants, still independent
after projection. By Schur--Weyl duality these are highest
weight vectors before projection in the symmetric algebra on
the tensor product of three alphabet spaces of dimension at
least $n$. The projection sets to zero the generators with
both first indices at most $l$. Multiply by one lifted
invariant with nonzero projection from each other group.
The products remain independent after projection because the
polynomial ring on the surviving generators is an integral
domain. Multiplication concatenates and averages over positions.
The weights add before projection, and the third highest
weight space is preserved under projection. Thus the resulting
invariants witness at least $b$ copies of the sum label.

First use this argument with $P_0$ for the row parts in the
two transposed layers. Transposing both source labels cancels
the sign twists. The assigned columns are separated, so the
result lies in the required $\mathcal C_l$. Duality
\cite[Lemma~3.3]{Sharp} transfers the same multiplicity to the
local $P_l$ image, as the position irreducibles are self-dual.
Now use the argument with $P_l$ for the column groups.
Their recorded first $k$ columns are separated for every
lift, so the products after projection lie in
$P_l\mathcal C_k(\theta,\theta)$ on the first two layers.
The double truncation and induction then give the assertion.

\subsection{One large piece and five smaller pieces}

We prove Proposition~\ref{prop:ppv-sublinear}.
If $8\lambda_1^2w\le2^{-128}n^2$, then
\eqref{eq:ppv-sub-hook} and Lemma~\ref{lem:ppv-source-degree} give
$g(\lambda,\lambda,\mu)\ge e^{-O(n)} f^\mu$ directly.
Otherwise $\lambda_1/N>2^{-66}x^{-1/2}$. Put
\[
 p=\left\lceil\frac{3\log(1/x)}{c_0c_1}\right\rceil,
 \qquad a=2p,\qquad \delta=x^{1/8},\qquad
 m=\lfloor(1-2\delta)d\rfloor.
\]
Here $p=O(\log n)$ and $\delta d\to\infty$, since $w\ge N$.
Among the given distinct inner lengths there are $\Omega(N^2)$
unordered pairs of different lengths and $O(N)$ possible sums.
Some sum occurs for $\Omega(N)$ pairs, necessarily disjoint.
Choose one index per length and combine the pairs in sets of
$p$, discarding the remainder. This gives $\Omega(N/p)$
disjoint sets of $a$ indices with a common sum $Q$ of lengths.
Use the truncations
\[
             S=2Q,\qquad R=4Q+(4a-1)(m-d).
\]
Since $ad\le Q\le aC_0N$ and $R\ge d+(4a-1)m$,
both thresholds are $O(pN)$ and at least $ad$ eventually.
Taking $r=\lfloor c_0a\rfloor\ge c_0p$ in
\eqref{eq:ppv-sub-tail} gives, with $E,k,l$ as in the
double truncation,
\[
 E\le2Cnx^3+2sZ,\qquad ad\max(k,l)\le Cnx^3+sZ.
\]
Thus $a(k+l)=O(xd)$, so the family suffices for either
$2k$ or $4l$ choices. We also have
\begin{equation}\label{eq:ppv-sub-E}
         E=\Omega(N/\sqrt x),\qquad 1000E\le w,
\end{equation}
since $E\ge\lambda_1-S$ and $p\sqrt x\to0$.

Split the columns of $\theta$ into three groups $X,Y,U$.
In the first layer put the first $k$ columns in $X$ and the
columns of $2k$ disjoint sets of sum $Q$ in $Y$.
In the second layer exchange these assignments. Their areas
agree by $kS=2kQ$, since the latter columns retain their
heights by self-conjugacy and $S>C_0N$. From the remaining
inner columns assign $d-(2a+1)k-m$ to $X,Y$, as evenly
as possible and identically in both layers, choosing heights
in $[d,C_0N]$. These choices are available since they use
$o(N)$ columns. Put all other columns in $U$, including all
outer columns. This separates the first $k$ columns.

In each of $X,Y$ the two widths $u,v$ are
$(1+o(1))\delta d$. All columns are inner, so the first
$d$ rows in each layer have constant lengths $u,v$,
respectively. Use rows $1,\ldots,v$ of the first layer
opposite rows $d-u+1,\ldots,d$ of the second, and pair their
complements. This separates the first $l$ rows because
$l=o(\delta d)$. The selected area is $uv$, and the
complementary area is at least $u(d-v)$. The entire group
has area $O(\delta n)$, including the exceptional columns
of total area $kS=O(xn)$.

In $U$ the layers coincide. Its row of index $i\le d$
has length $m+\min(\lambda_i,R)-d$. Pair the first $l$
rows of one layer with the rows of $4l$ disjoint sets of
sum $Q$ in the other. These sets can be reused independently
of the column choices. The areas agree because
\[
               m+R-d=4\bigl(Q+a(m-d)\bigr).
\]
The two selections are disjoint since $R>C_0N$. Add the
same $\lfloor\delta d\rfloor$ further inner indices to both,
avoiding the selections and using lengths in $[d,C_0N]$ in
$\lambda$. Again only $o(N)$ indices are needed. This part
separates the first $l$ rows and has area between
$m\lfloor\delta d\rfloor$ and $lR+C_0N\delta d=O(\delta n)$.
Its complement is the large piece.

Number the pairs $(\alpha_i,\beta_i)$ with the large one
last and write $x_i=|\alpha_i|=|\beta_i|$. We have
\[
 \sum_i x_i=n-E,\qquad \min_i x_i=\Omega(\delta^2n),
 \qquad \sum_{i<6}x_i=O(\delta n),\qquad x_6\ge n/2 .
\]
Each source embeds in $\lambda$ and has largest hook at
most $R+S=O(pN)$. For arbitrary $\xi_i\vdash x_i$ with
$H(\xi_i)\le H(\mu)$,
\[
 \frac{H(\alpha_i)H(\beta_i)H(\xi_i)}{x_i^2}
          =O(p^2x/\delta^4)=o(1).
\]
Consequently all six coefficients are positive by
\eqref{eq:ppv-sub-hook}, and the last one is at least
$e^{-O(n)}f^{\xi_6}$.

\subsection{Allocating the target by column weights}

Put $F=F_n(\mu)=F_n(\mu')$ and $q=\lceil2N\rceil$.
We will select an orientation $\nu\in\{\mu,\mu'\}$ and
allocate its columns among the six capacities $x_i$.
Call a column short if its height is at most $q$, and
economical if its total weight divided by its height is
at most $100F/n$. The columns failing the latter bound
have area at most $n/100$.

If both sides of $\mu$ are at least $4E$, choose an
orientation with at least $n/3$ cells in short columns.
Indeed, the intersection of the columns higher than $q$
and the rows longer than $q$ has at most $(n/q)^2\le n/4$
cells. In the other case orient with the longer side as
the first row. Write $W=\nu_1$, $h=\nu'_1$. In both cases
$W\ge4E$ and $q/E=O(\sqrt x)$.

Give each of the five small groups $q$ of the shortest
$5q$ columns and reserve the next shortest $E$ columns
for the large group. All these columns are short, since at
most $n/q$ are higher than $q$. The first $5q$ together
have area at most $5qn/W=O(\sqrt x)n=o(\delta^2n)$ and
weight at most $5qF/W=O(\sqrt x)F$. Both estimates follow
by averaging, since the areas and total weights of columns
decrease weakly with their indices.

If both sides are at least $4E$, the reserved columns
together have area at most $(E+5q)n/W\le(1/4+o(1))n$.
There remains a positive fraction of $n$ in short economical
columns. Fill the five small groups successively with these
until each first reaches its capacity. The total demand is
$O(\delta n)$ and each excess is at most $q$.

Otherwise $h<4E$ and $W=w\ge1000E$. Set aside the next
$6(h+q)$ shortest columns for filling gaps. They are short,
and their indices exceed $E$. Together with the reserved
columns they have area less than $n/20$ by averaging.
Fill each small group from the remaining economical columns,
now allowing all heights, until full or the next column
would exceed its capacity. Leave that column available.
Any gap is less than $h$. Fill it from the set just put
aside, stopping at the first attainment of capacity.
The five gaps together with the excesses use at most
$5(h+q)$ cells, so this set suffices. Their weight is
$O(E\log((n+1)/E))=O(n)$. Again the economical columns
are ample, since the five groups take only $O(\delta n)$
cells in total.

Assign every remaining column to the large group. Its
excess equals $E$ minus the five other excesses and is
between $0$ and $E$, since $5q<E$. In each group remove
one cell from the bottom of as many of its reserved columns
as its excess requires. Sort the reduced heights to obtain
$\xi_i'$ with $|\xi_i|=x_i$ and $H(\xi_i)\le H(\mu)$.
The sorted union $(\sum_i\xi_i)'$ lies coordinatewise
between $(\max(0,\nu'_j-1))_j$ and $\nu'$, by monotonicity
of sorting. Thus $\nu/(\sum_i\xi_i)$ is a horizontal strip
of size $E$.

The columns assigned to the five small groups have weight
$O(\delta)F+O(n)$ by the preceding estimates. The cells
removed from the large group cost at most
$E\log((n+1)/E)=O(n)$, since their column indices exceed
$E$. Sorting the retained heights can only increase the
total weight of the remaining cells relative to their
original positions. Indeed, after closing the gaps between
columns, every interchange moving a taller column left
increases the weights of the cells below the shorter column.
It follows from \eqref{eq:ppv-sub-weight} that
\[
         \log f^{\xi_6}\ge(1-O(\delta))\log f^\mu-O(n).
\]
By the multiplicity assertion for \eqref{eq:ppv-long-split}
and Pieri's rule, $g(\lambda,\lambda,\nu)\ge
e^{-O(n)}f^{\xi_6}$. Conjugating $\nu$ does not change
this coefficient because $\lambda=\lambda'$. This proves
Proposition~\ref{prop:ppv-sublinear}.\hfill$\square$

\subsection{The full dimension up to an exponential factor}

\begin{corollary}\label{cor:ppv-sublinear}
Under the hypotheses of Proposition~\ref{prop:ppv-sublinear},
suppose there are $\Omega(N)$
disjoint pairs of inner rows of lengths in $[d,C_0N]$,
differing by one in each pair, with all these lengths distinct.
Then
\[
                 g(\lambda,\lambda,\mu)\ge e^{-O(n)}f^\mu .
\]
\end{corollary}
\begin{proof}
If $x\le(\log n)^{-8}$, use the proposition and
$(f^\mu)^2\le n!$. Otherwise orient the target $\nu$ with
$\nu_1=w$. Put $J=\lceil2/x\rceil$. Since
$\nu_{J+1}\le n/(J+1)\le w/2$, there is some $j\le J$ with
\[
                   \nu_j-\nu_{j+1}\ge x^2n/6 .
\]
We delete the longest rows and columns of the source, adding
enough distinct lengths to make the two deleted diagrams
supply rectangles of height $j$.

Put $i=\lfloor x^6 N\rfloor$ and
$r=\lceil9\log(1/x)/c_1\rceil$. Since $x>(\log n)^{-8}$, we have $Z=O(x^6n)$. Thus
\eqref{eq:ppv-sub-tail} gives
\[
 \sum_{\lambda_a\ge rN}\lambda_a=O(x^6n)=o(irN),
 \qquad \lambda_{i+1}\le rN,\qquad
 \sum_{a\le i}\lambda_a\le irN+O(x^6n)=o(x^4n).
\]
Choose a multiple $u$ of $j$ in $[x^3N,x^3N+j)$.
Extend the first $i$ indices to a set $I$ of $u$ inner
indices with $\sum_{a\in I}\lambda_a$ divisible by $j$.
Indeed, outside the first $i$ choose $j$ of the given pairs
and $u-i-j$ further indices from the other pairs, possible
since $j=o(x^3N)$ and $u=o(N)$. Choosing one endpoint
from each of the $j$ pairs varies the sum through consecutive
integers and leaves all added lengths distinct.

Delete the rows indexed by $I$ and then the columns indexed
by $I$. Let $\sigma$ be the partition of deleted row lengths,
$\pi$ the partition of deleted column heights after the row
deletion, and $\beta$ the remaining diagram. Every deleted
column loses exactly $u$ cells in the first step, since all
indices are inner. Thus $|\pi|=|\sigma|-u^2$, and both areas
are multiples of $j$ of order $x^3n$, since $u=o(d)$.
In each deleted diagram the rows of any one length have
total area at most
\[
                  \sum_{a\le i}\lambda_a+C_0N=o(x^4n).
\]
This is less than the diagram's area divided by $j$.
Consequently its square contains the rectangle of height
$j$ of that area. Indeed, transpose both factors and group
the columns by height. The constant output equal to the
height supplies a trivial factor on each group by reversing
the letters in each column. The ordered outputs give the
induction of these factors by \cite[Lemma~2.1]{Simultaneous},
and the rectangle dominates the group sizes by the preceding
bound, so Young's rule applies.

Write $k=|\sigma|+|\pi|=O(x^3n)$. Subtracting the two
rectangles componentwise from $\nu$ gives a partition $\xi$,
since $k/j\le\nu_j-\nu_{j+1}$ eventually. The self-conjugate
remainder $\beta$ has width at most $rN$, so
\[
             H(\beta)^2 H(\xi)=O(r^2xn^2)=o(|\beta|^2).
\]
By \eqref{eq:ppv-sub-hook} and Lemma~\ref{lem:ppv-source-degree},
$g(\beta,\beta,\xi)\ge e^{-O(n)}f^\xi$.
Semigroup monotonicity \cite[(2.11)]{Panova} preserves this
lower bound on restoring the columns and then the rows,
transposing both sources for the row union.
Finally the $k$ deleted target cells lie in the first $j$
rows. Their total weight is at most
\[
     j\sum_{b=1}^{k/j}\log\frac{n+1}{b}
       \le k\log\frac{ej(n+1)}{k}=O(n).
\]
Equation~\eqref{eq:ppv-sub-weight} now gives
$f^\xi\ge e^{-O(n)}f^\mu$, as required.
\end{proof}

\subsection{A dimension bound for a linear longest side}
\label{sec:ppv-linear-dim}

\begin{proposition}\label{prop:ppv-linear-dim}
Fix $0<x_0\le1$, $0<c_0\le1$ and $C,c_1>0$.
Let $\lambda=\lambda'\vdash n$ have $d\ge c_0N$ and satisfy
\[
       \sum_{\lambda_i\ge rN}\lambda_i
              \le Ce^{-c_1r}n+o(n)
                 \qquad(r\ge2,\ r\text{ integral}),
\]
with a uniform error. Suppose the interval condition of
Lemma~\ref{lem:ppv-arm-windows} holds. Then for all sufficiently
large $n$ and every $\mu\vdash n$ with
$\max(\mu_1,\mu'_1)\ge x_0n$,
\[
                    g(\lambda,\lambda,\mu)\ge e^{-O(n)} f^\mu .
\]
The implicit constant depends only on $x_0,c_0,C,c_1$.
It suffices to impose the interval condition for a single
fixed integer $B$ chosen in the proof.
\end{proposition}

\begin{proof}
At the first step we remove all very long rows and columns.
The remaining source has width bounded by a constant times its
Durfee size. We maintain this bound as the diagram shrinks,
so each further step either gives the dimension estimate
directly or removes a fixed fraction of the area.

\paragraph{Removing two rectangles.}
Let the current source $\Lambda=\Lambda'$ and target $\nu$
have size $m$, and put $r=d(\Lambda)$. If the longer side of
$\nu$ has length at least $ym$ for some $0<y\le1$, transpose
the target if necessary to put that side first. This preserves
both the coefficient and the dimension. Set
\[
              J(y)=\lceil2/y\rceil,\qquad \Delta(y)=y^2/6.
\]
Since $\nu_{J(y)+1}\le ym/2$, some $1\le j\le J(y)$ satisfies
$\nu_j-\nu_{j+1}\ge\Delta(y)m$.

Choose $u$ inner indices, with $u$ and the sum of their row
lengths both divisible by $j$. Delete these rows and then the
columns of the same indices. Denote the partition of deleted
row lengths by $\sigma$, the partition of column heights at
deletion by $\pi$, and the remaining diagram by $\Lambda_*$.
All selected indices are at most $r$. Hence $\Lambda_*$ is
self-conjugate of Durfee size $r-u$ and $\pi$ is obtained
by subtracting $u$ from each of the $u$ parts of $\sigma$.
In particular $|\pi|=|\sigma|-u^2$ is divisible by $j$.

Suppose for each of $\sigma,\pi$ the rows of any one length
have total area at most the diagram's area divided by $j$.
Then each square contains its rectangle of height $j$ by
the constant-output argument of Corollary~\ref{cor:ppv-sublinear}.
If $k=|\sigma|+|\pi|\le\Delta(y)m$, subtract these rectangles
componentwise from $\nu$ to obtain a partition $\xi$.
Restoring the columns and then the rows by semigroup
monotonicity \cite[(2.11)]{Panova} gives the first of the bounds
\begin{equation}\label{eq:ppv-linear-transfer}
 \begin{aligned}
 g(\Lambda,\Lambda,\nu)&\ge g(\Lambda_*,\Lambda_*,\xi),\\
 f^\nu&\le \binom{m}{k}j^k f^\xi\le(1+j)^m f^\xi .
 \end{aligned}
\end{equation}
For the dimension bound record the $k$ labels in the removed
cells of a standard tableau and the row of each such label.
The entries in each row are increasing, and the standardized
tableau on $\xi$ determines the rest.

\paragraph{Choice of the first indices.}
Write $J_*=J(x_0)$ and $\Delta_0=\Delta(x_0)$. Choose a
fixed integer $B\ge2$ large enough that
\[
            Ce^{-c_1 B}<\frac{c_0\tau}{200J_*},
            \qquad \tau=\min\{c_0/16,\Delta_0/(16B)\}.
\]
Thus the total area of rows of length at least $BN$ is at most
$c_0\tau n/(100J_*)$ eventually. Fewer than $\tau N/4$
rows have this length or greater. All original inner indices
after the first $\lfloor\tau N/4\rfloor$ therefore have arms
in $[0,BN]$.

Put $\ell_n=\lceil N/(\log n)^2\rceil$. Every $\ell_n$ consecutive
original inner indices in this range contain at least
$\rho_B\ell_n$ disjoint pairs of adjacent rows whose lengths
differ by one. Indeed their distinct arms span at least
$\ell_n$ integers, and the interval condition within this span
supplies the pairs. Each pattern $0,1,0,1,0$ gives adjacent
arms differing by two. Also every inner row length below $BN$
occurs at most $\ell_n$ times among the inner rows, since a run
of $\ell_n$ equal lengths would give $\ell_n$ consecutive occupied
arm indices in $[0,BN]$.

Apply the step with $y=x_0$. Take
$u=j\lfloor\tau N/j\rfloor$ and select the first $u-j+1$
indices. For the other $j-1$ indices take one endpoint of
each of $j-1$ disjoint pairs in the next $\ell_n$ inner indices.
The choices vary the sum through $j$ consecutive integers,
so it can be made divisible by $j$. For $j=1$ no adjustment
is needed. The estimates
\[
 |\pi|\ge u(d-u)\ge c_0\tau n/4,\qquad
 k\le2|\sigma|\le 2B\tau n+2c_0\tau n/(100J_*)
                      \le\Delta_0 n
\]
hold eventually. An equal-length group in $\sigma$ has area
at most $\max\{BN\ell_n,c_0\tau n/(100J_*)\}<|\pi|/J_*$.
Subtracting $u$ preserves the groups and decreases their
areas in $\pi$. This verifies \eqref{eq:ppv-linear-transfer}.

\paragraph{Width of the remaining source.}
If $b$ original indices have been deleted, denote their set by
$I_b$ and write $[v]=\{1,\ldots,v\}$ for $v\ge1$.
After the first step we have
\begin{equation}\label{eq:ppv-linear-prefix}
                [b-\ell_n]\subseteq I_b\subseteq[b+\ell_n].
\end{equation}
We will preserve these inclusions. The current inner rows
are the remaining original inner rows with $b$ subtracted
from their lengths. In particular $r=d-b$, and every group
of equal inner lengths has at most $\ell_n$ members.

As long as $r\ge N/(2\sqrt{\log n})$, the current width is
at most $Ar$ for $A=5/\rho_B$. To see this, let $a$ be the
first remaining original index and $v=\lambda_a-a$ its
original arm. Then $b-\ell_n<a\le b+1$ and $v\le BN$.
There are exactly $d-a+1\le r+\ell_n$ original arms in
$[0,v]$. Splitting this interval into disjoint intervals of
length $\ell_n$ and a remainder gives
$\rho_B(v+1-\ell_n)\le r+\ell_n$. Since $\ell_n=o(r)$, the
current width $\lambda_a-b\le v+1$ is at most $Ar$.
Thus $r^2\le m\le A^2r^2$, and the source is a nonsquare
since $r>\ell_n$.

\paragraph{Iteration and stopping.}
Whenever $r\le N/\sqrt{\log n}$ we stop. Otherwise first
test the hypothesis of \eqref{eq:ppv-sub-hook} on the current
triple. If it holds, that estimate gives
$g(\Lambda,\Lambda,\nu)\ge e^{-O(m)}f^\nu$, since
\[
        \frac{(f^\Lambda)^2}{m!}\ge\frac{m!}{(2Ar)^{2m}}
                                 \ge (4eA^2)^{-m}.
\]
If the test fails, then
$8A^2r^2\max(\nu_1,\nu'_1)>2^{-128}m^2$, so we can use
the step with the fixed $y=2^{-131}/A^2$. Put
$\zeta=\Delta(y)/(8A)$ and $u=j\lfloor\zeta r/j\rfloor$.
As $j\le J(y)$ is bounded and $\ell_n=o(r)$ uniformly, we have
$u-j+1\ge\ell_n$ and $u\ge\zeta r/2$ eventually.

Take the first $u-j+1$ current inner indices. Together with
$I_b$ these form exactly $[b+u-j+1]$ by
\eqref{eq:ppv-linear-prefix}. Thus the next $\ell_n$ indices
are consecutive original inner indices, all still present.
Their row differences are unchanged by subtracting $b$.
Choosing one endpoint of each of $j-1$ pairs there adjusts
the residue as before and gives \eqref{eq:ppv-linear-prefix}
with $b+u$ in place of $b$. The bounds
\[
 |\pi|\ge u(r-u)\ge\zeta r^2/4,\qquad
 k\le2uAr\le\Delta(y)m,\qquad
 \ell_n Ar<|\pi|/J(y)
\]
verify all requirements for \eqref{eq:ppv-linear-transfer}.
The size drops by at least $\zeta m/(4A^2)$, and the new
Durfee size is at least $r/2$.

Thus if we reach the stopping threshold, the final Durfee
size is still at least $N/(2\sqrt{\log n})$. Its square
contains the remaining target by \cite[Theorem~1.1]{Panova},
since the source is a nonsquare of width at most $Ar$.
Here $m\le A^2 n/\log n$ and $f^\nu\le\sqrt{m!}=e^{O(n)}$,
so positivity suffices. Finally the sizes at the successive
steps sum to $O(n)$ by geometric decrease, and $j$ stays
bounded. Iterating \eqref{eq:ppv-linear-transfer} proves the
claim.
\end{proof}

\section{Truncation of the target and removal of columns}
\label{sec:ppv-area}

\subsection{The mass remaining after truncation}

We show that a small multiplicity forces almost all cells of
the target into long rows or columns. The lengths are measured
on a scale depending on the first part of the source.

\begin{proposition}\label{prop:mass}
Let $\lambda=\lambda'\vdash n$, $L=\lambda_1$ and $d=d(\lambda)$.
Use $N,Z$ from Section~\ref{sec:random} and put $Y=N^3/Z$.
Suppose $d\ge c_0 N$, that at least $c_0N$
integers $u$ in $[d,C_0N-1]$ have both $u$ and $u+1$ among
the parts of $\lambda$, and that
\[
 \sum_{i:\,\lambda_i\ge rN}\lambda_i
          \le C e^{-c_1r}n+sZ\qquad(r\ge r_0,\ r\text{ integral}).
\]
Fix $c_0,C_0,C,c_1,r_0,s,B>0$. There exists $C_*>0$,
depending only on these constants, such that for all
sufficiently large $n$, every $\mu\vdash n$ with
\[
       H(\mu)\le BZ,\qquad
       g(\lambda,\lambda,\mu)<e^{-C_*n}f^\mu
\]
satisfies
\[
 \#\{(i,j)\in\mu:\ \mu_i<q,\ \mu'_j<q\}
 <\frac n{\log n},\qquad q=\frac{N^3}{L(\log n)^3}.
\]
In particular $L\ge Y/(B(\log n)^3)$. After conjugating $\mu$
if necessary, we have $\mu_K\ge q$ for every fixed $K$ and
all sufficiently large $n$.
\end{proposition}

\begin{proof}
Splitting the columns of a diagram into groups expresses it
as the componentwise sum of the resulting shapes. We will
split each diagram into three groups of columns of matching
areas. If the three resulting triples are positive, semigroup
monotonicity \cite[(2.11)]{Panova} bounds the original
coefficient below by the largest of their coefficients.
Taking all but $O(n/\log n)$ cells of the target in the first
group will keep the loss in its log degree to $O(n)$. We
choose the remaining columns to fit in a square of side
$\lfloor q\rfloor$ for the other two triples.

\medskip\noindent\textit{Preparing exact choices of area.}
Put $\varepsilon=1/(8\log n)$ and choose an integer
$R>\max(C_0,r_0,1)$ with $2Ce^{-c_1R}<\varepsilon/4$
and $R=O(\log\log n)$.
In each copy of $\lambda$ we will twice be able to select
columns of any integer area $m$ from the current diagram
of area $M$, provided
\[
              m\ge\varepsilon n,\qquad M-m\ge\varepsilon n .
\]
The chosen piece will have hook at most $2RN$. We retain
the original indices of the columns. Their heights do not
change when other columns are removed.

Let $k=\lceil N^{2/3}\rceil$. Reserve two disjoint families
of column pairs, one for each step. Take heights strictly
greater than $d$ and at most $C_0N$, hence indices at most $d$.
In each family take $k$ pairs with difference one. There are
enough disjoint pairs, since one can restrict to starting
heights of the same parity and omit $d$. There remain
$\Omega(N)$ distinct heights.
For each family choose another set of $\Omega(k)$ unused
heights in one interval of $k$ consecutive integers. Indeed
the full range is covered by $O(N/k)$ such intervals, and
each choice uses only $O(k)=o(N)$ columns. Pair
the shortest quarter of the chosen columns with the tallest
quarter. These extra pairs have differences between $\Omega(k)$
and $k$. Thus the subset sums of the differences in a family
include every integer from zero to at least $\Omega(k^2)$.
Indeed the unit differences give $[0,k]$, and each further
difference extends the interval without leaving a gap.

Use as ordinary columns the unreserved ones of original index
and height at most $RN$. The total area excluded by the
index and height restrictions is at most
\[
         2\sum_{i:\,\lambda_i\ge RN}\lambda_i
            \le 2Ce^{-c_1R}n+2sZ.
\]
Indeed the area in columns of index greater than $RN$ is at
most the total size of rows longer than $RN$, and $\lambda$
is self-conjugate. Excluding the reserved columns costs
$O(kN)=o(\varepsilon n)$ more. Since $Z\log n=o(n)$, the available ordinary
columns have area at least $M-\varepsilon n/2$ at either step.

First select the shorter column of each pair in the family for
this step. Their total area is $O(kN)=o(\varepsilon n)$.
Append ordinary columns until the next one would exceed $m$.
The deficit is less than $RN$, hence smaller than the available
range of subset sums since $RN=o(k^2)$. Switching to the longer
member of the appropriate pairs gives exactly $m$. The selected
columns all have original index and height at most $RN$, giving
the promised hook bound.

\medskip\noindent\textit{The large first piece.}
Mark the cells $(i,j)$ with $\mu_i<q$ and $\mu'_j<q$.
Suppose there are at least $n/\log n$ marks. Among the columns
containing marks, keep columns up to the first total area
$u\ge n/\log n$. Since each adds at most $BZ=o(n/\log n)$,
\[
                  8\varepsilon n\le u\le\frac{2n}{\log n}.
\]
Every kept column $j$ has height $\mu'_j<q$ and contains a
mark in a row $i$ with $j\le\mu_i<q$. Thus the kept columns
form a diagram with both dimensions at most $\lfloor q\rfloor$.

Take all other columns as the first target piece $\beta$,
of area $m=n-u$. Choose the same columns of area $m$ in
both sources, giving a shape $\alpha$ with $H(\alpha)\le2RN$.
Then $H(\alpha)^2H(\beta)\le4R^2N^2 BZ=o(m^2)$.
Therefore Lemma~\ref{lem:ppv-source-degree} applies.
Since $\beta\subseteq\mu$, each hook of $\beta$ is at most
the corresponding hook of $\mu$. It follows that
$f^\beta\ge(m!/n!)f^\mu\ge n^{-u}f^\mu\ge e^{-2n}f^\mu$.
Panova's quantitative estimate \eqref{eq:ppv-sub-hook} now gives
\[
 g(\alpha,\alpha,\beta)
 \ge e^{-m}\frac{(f^\alpha)^2 f^\beta}{m!}
 \ge e^{-C_*n}f^\mu
\]
for a constant $C_*$ depending only on the fixed parameters.

\medskip\noindent\textit{The two remaining triples.}
Choose kept columns of the target up to the first area
$y\ge u/2$. Since $y\le u/2+BZ$ and $u\ge8\varepsilon n$,
both $y$ and $u-y$ are at least $\varepsilon n$. Take columns
of area $y$ from the first remaining source and of area $u-y$ from
the second. Pair each selected piece with the complement of
the other selection. Thus each of the final two triples has a
source of hook at most $2RN$, while the other source has hook
at most $2L$. Their hook products are at most
\[
        2RN\cdot 2L\cdot 2q
          =\frac{8Rn^2}{(\log n)^3}
          =o\bigl((\varepsilon n)^2\bigr).
\]
Panova's criterion \cite[Theorem~1.4]{Panova} now applies
to both remaining triples. Adding the three triples
gives $g(\lambda,\lambda,\mu)\ge g(\alpha,\alpha,\beta)$,
contrary to the assumed upper bound.

Finally the rows and columns of length at least $q$ cover
more than $n-n/\log n$ cells. Thus $q\le BZ$, giving the
claimed lower bound on $L$. In one direction there are at least
$(n-n/\log n)/(2BZ)$ such lines, a quantity tending to infinity.
This gives the last assertion.
\end{proof}

\subsection{Matching the shorter distinguished columns to a prefix}
\label{sec:star}

We need a refinement of the column removal in
\cite[Lemma~4.2]{Sharp}. Fix integers $k,R\ge1$. Suppose that $k$ columns of a diagram
$\alpha$ have heights $L_1\ge\cdots\ge L_k\ge R$, and that all
other columns have height at most $R$. We take the first $k$
as distinguished. Among the ordinary columns select $a$ of
them to be removed in full. Also choose $b$ row indices, or
\emph{marks}, in $[R]=\{1,\ldots,R\}$. Delete the distinguished
columns, the full columns and the marked rows to obtain $\kappa$.

An item is a full column, with size its height, or a mark, with
size the number of remaining ordinary columns reaching that mark.
Let $p$ be the total size of the items, and put
\[
            M=\sum_{i=1}^k L_i,\qquad C=M-p .
\]
Assume that the full heights, the marked indices and the sizes
of all items are at most an integer $0\le Q\le R$. The number of
ordinary columns remaining after full removal that meet at least
one mark is also at most $Q$, since their sets for the different
marks are nested. All indices refer to the diagram before deletion. Omit items of size zero.

\begin{lemma}\label{lem:ppv-star}
If $C\ge2kR$, there is a partition $\rho\vdash M+p$ such that
\begin{equation}\label{eq:ppv-star}
     (S^\alpha)^{\otimes2}\ \supseteq\
     (S^\kappa)^{\otimes2}*S^\rho
\end{equation}
and
\[
 \rho_1\le C+2kQ,\quad
 \rho_{5k+1}\le2kQ,\quad
 \rho_{5k+a+1}\le b,\quad
 \ell(\rho)\le 5k+a+2kQ .
\]
If in addition some $1\le h\le k$ satisfies
\[
                    2kR+2kQ\le C\le\sum_{i=1}^h L_i ,
\]
we can impose the additional first-row bound
\begin{equation}\label{eq:ppv-shorter}
              \rho_1\le C-2kR+4hR+2kQ .
\end{equation}
\end{lemma}

\begin{proof}
The first assertion is \cite[Lemma~4.2]{Sharp}. We detail the
change of layout for \eqref{eq:ppv-shorter}. There are enough whole
items to fill each column $i>h$ up to a remainder
$c_i\in[R,R+Q]$, since $p\ge\sum_{i>h}L_i$.
Fill these columns successively up to capacity $L_i-R$,
stopping in each just before the next item would exceed its
capacity. Assign all remaining items to the first $h$ columns,
again with capacities $L_i-R$. This is possible because the
total spare capacity there after the assignment is
\[
            C-\sum_{i>h}c_i-hR\ge kR .
\]
If an item failed to fit, all $h$ residual capacities would
be less than $Q\le R$. We have therefore specified, in both
layers identically, how to place the full columns and all the
positions associated to each mark. Let $c_i$ be the remaining
heights also for $i\le h$, and put $a_0=\sum_{i>h}c_i$.

Pair every remaining position of a column $i>h$ on the left
with a high slot in the first $h$ columns on the right,
reserving $R$ low slots in each of those $h$ columns. Here
low means at most $R$. This is possible because
\[
                  C-2a_0\ge 2hR.
\]
Exhausting a demand or a supply at each step uses at most
$k-1$ ordered pairs of columns. Use the transposed allocation
in the other direction. The first $h$ columns now have equal
remaining heights on the two sides, each at least $R$, with
sum $C-2a_0$. The usual layout of \cite[Lemma~4.2]{Sharp}
on these columns pairs the low slots on one side with high
slots on the other, using at most $3h-2$ further ordered
pairs. Thus the low slots are disjoint throughout, and there
are at most $5k$ common blocks.

In the word realization, alternate $1,\ldots,h$ on every column
of height $h$. Call letters at most $R$ low. For clarity we recall how the projection in \cite[Lemma~4.2]{Sharp}
uses such a layout. Retain coordinates with exactly $C-2kR$
high--high positions and with no mark in either layer of a
low--low position. This forces every low letter in a distinguished
column to occupy a common position opposite a high letter.
Every remaining ordinary column then uses all its marks outside
the low--low set. The low--low set is fixed for this layout, and
on it the two residual column systems vary independently. The
projection factors as their two alternations and a nonzero vector
$v$ on the other $M+p$ positions. Distinct low--low sets have
disjoint coordinates. The proof of \cite[Lemma~4.2]{Sharp} thus
gives \eqref{eq:ppv-star} with the cyclic span of $v$ in place
of $S^\rho$. The two assignments are identical, the low slots in the
common positions are disjoint and the number of nonempty common
blocks is at most $5k$. Thus the merged symmetrizations and mark
alternations in \cite[Lemma~4.2]{Sharp} yield a nonzero submodule
of this cyclic span on which all four original bounds hold.
We show that \emph{every} label of the original cyclic span
satisfies \eqref{eq:ppv-shorter}.

The positions common to two of the first $h$ columns have
total size $C-2a_0$. In either direction, partition the other
$a_0$ positions by the index of the column in the prefix.
Fix the word on these positions on the side of the columns
$i>h$. This fixed word has exactly
$u=a_0-(k-h)R$ high letters there, since all $R$ low letters of
each column $i>h$ lie on these positions. Thus among any
$hR+u+1$ positions two have the same low letter and the same
opposing column index. Interchanging them negates the high
alternation within that column. Symmetrizing on any $hR+u+1$
positions therefore annihilates $v$ in each direction.
Each of the two item sets, in turn, has the
first-row bound $kQ$ from \cite[Lemma~4.2]{Sharp}, since the
low alphabet there has size at most $Q$ and the high letters
alternate inside each of $k$ columns.

Restrict first to independent permutations on these five sets.
By branching, the bound on a symmetrization bounds the first
row of every label in the resulting cyclic module. The full
cyclic module is a quotient of its induction, so the
Littlewood--Richardson rule bounds every first row by
\[
 C-2a_0+2(hR+u)+2kQ=C-2kR+4hR+2kQ .
\]
This proves the refinement.
\end{proof}

\section{The necessary size of the first rows}
\label{sec:ppv-support}

For a fixed $s\ge3$ take sources in $\mathcal R_n(s)$.
Put
\[
       Y=N^3/Z=Z/(c\log n),\quad
       V=Z/(\log n)^4,\quad
       Q=\lceil D\rceil,\quad D_-=(1-1/\sqrt{\log n})D.
\]
In particular $N^{4/3}\log n=o(V)$. We prove a necessary
condition for a small multiplicity in terms of an initial
segment of the source. The cutoff for long lines in the target
will be quite low, so that the same condition can be used for
families with a specified number of rows.

\begin{proposition}\label{thm:deterministic}
Fix $B_0>0$. There is a constant $C_2>0$ such that along any
sequence of sources as above and targets satisfying
\begin{equation}\label{eq:small-dim}
                H(\mu)\le B_0Z,\qquad
                g(\lambda,\lambda,\mu)< e^{-C_2 n} f^\mu ,
\end{equation}
the following holds. There is an integer $1\le k\le N^{1/3}$
depending only on $\lambda$. Put
\[
   K=100(k+1),\quad W=\max(\mu_K,\mu'_K),\quad
   M=M_k,\quad q_0=20N^{1/3}Q ,
\]
and let $A,B$ count the rows and columns, respectively, of
length at least $q_0$, orienting $\mu$ so that $W=\mu_K$.
Then
\begin{equation}\label{eq:near-cap}
 \begin{gathered}
    W=\Omega(V),\qquad (A+B)W\ge(1-o(1))n,\\
    W+D(A+B)\le M+o(Z)\le M_{J_0}+o(Z).
 \end{gathered}
\end{equation}
In particular $M_{J_0}\ge(2-o(1))Z$.
\end{proposition}

\begin{proof}
Take $C_2$ at least the constant in Proposition~\ref{prop:mass}.
We shall increase it below by a fixed amount if needed.
With $L=\lambda_1$ we have
\[
      L\ge\frac{Y}{B_0(\log n)^3}=\Omega(V),\qquad
      L\le M_{J_0}\le(s+o(1))Z .
\]
Hence $q=N^3/(L(\log n)^3)=\Omega(V)$, and lines of length
at least $q$ cover all but $o(n)$ cells of $\mu$.
Since $KH(\mu)=o(n)$ for all the indicated $k$, we get
$W\ge q>q_0$, so $A\ge K$. Lines with index at least $K$
have length at most $W$ in both orientations. This proves
the first line of \eqref{eq:near-cap}.

\medskip\noindent\emph{A prefix with enough available height.}
Put $R=\max(Q,\lambda_{k+1})$. We choose $k$ and an auxiliary
integer $1\le h\le k$ so that
\begin{equation}\label{eq:k-tools}
 \begin{gathered}
 \lambda_k\ge3Q,\qquad
 kR=o(M_h),\qquad hR=o(V),\qquad
 R=O(Z/N^{3/10}+Q).
 \end{gathered}
\end{equation}
To do this, consider disjoint index intervals $(b,j]$
with $N^{3/10}\le b<j\le N^{1/3}$ and
$j/b\sim(\log n)^6$. There are
$\Omega(\log n/\log\log n)$ such intervals by taking consecutive
points of a geometric progression and rounding.
The sum of $\log(M_j/M_b)$ over them is $O(\log\log n)$
by the bounds on $L$ and $M_{J_0}$. Take an interval minimizing
this ratio. Then $M_j=(1+o(1))M_b$, and
\[
               (j-b)\lambda_{j+1}\le M_j-M_b=o(M_b).
\]
If $\lambda_{j+1}\ge3Q$ take $k=j$, $h=b$.
Here $hR=O(Z/(\log n)^6)=o(V)$ and $R\le M_j/j$.
Otherwise take $k=\#\{i:\lambda_i\ge3Q\}\le j$ and $h=1$.
We have $k\ge1$ since $L=\Omega(V)$, and $kR\le3jQ=o(V)$.
This proves \eqref{eq:k-tools}.

\medskip\noindent\emph{Choosing the rows and columns to be removed.}
Suppose that on some subsequence
\[
                 W+D(A+B)>M+\gamma Z
\]
for a fixed $\gamma>0$. Decrease $\gamma$ so that $\gamma<1$.
Since $KD=o(Z)$ and $M=O(Z)$, we still have
\[
             W+D_-(A-K+B)\ge M+\gamma Z/2.
\]
Here we used $W+(1-u)D(A+B)\ge(1-u)(W+D(A+B))$
for $u=1/\sqrt{\log n}$.

Take a list of
$\min(A-K+B,\lceil(s+2)n/Z\rceil)$ inner indices outside
$[k]$ with lengths in $[D_-,D]$. There are enough by the
definition of $\mathcal R_n(s)$ since $n/Z=o(n^{1/4})$.
Its sum of lengths plus $W$ is still at least $M+\gamma Z/2$,
as $Dn/Z=Z$. In an initial segment of the list take the first
$a$ entries, up to $A-K$, for a set $I$ and the remaining
$b$ for $J$. Thus $a\le A-K$, $b\le B$. Write
$T_0=\sum_{i\in I\cup J}\lambda_i$.

Choose the initial segment as follows.
\begin{enumerate}
\item If $W\ge16kR$, put $\Delta=\min(W/4,\gamma Z/4)$.
Take the shortest segment, possibly empty, for which
$M-T_0\le W-\Delta$. Existence follows from the preceding
surplus. If it is nonempty then $M-T_0>W-\Delta-D$.
If it is empty then $M\ge4kR$ eventually by \eqref{eq:k-tools}.
\item If $W<16kR$, then $W=o(Z)$. Use the shortest segment
for which
\[
                M-T_0\le 2kR+W/4.
\]
The right side is $o(M_h)$ and the sum of the list exceeds
$M$, so this segment exists and is nonempty. The overshoot
is at most $D$.
\end{enumerate}

\medskip\noindent\emph{Two applications of column removal.}
Delete columns indexed by $F=[k]\cup I$, marking the rows $J$.
Transpose the remainder and repeat this operation with the
same original indices. In the second step the current columns
are indexed by the original rows outside $J$, and the current
rows by the original columns outside $F$. Use their ranks in
the remaining order. We adapt
the two removals in \cite[\S4.5, proof of Theorem~1.2(1)]{Sharp}.
The parameters now have different
scales, so we give the checks.

Put $u=k+a$. Use $R$ for the first operation and
$R_2=\max(Q,\lambda_{k+1}-u)$ for the second.
The distinguished columns at the second step have heights
$\lambda_i-u$, $1\le i\le k$, all at least $2Q$ for large
$n$. Every other inner column has height at most
$\lambda_{k+1}-u$, and the outer columns have height at most
$d\le Q$. In both steps all the item sizes, full column heights
and marked indices are at most $Q$. Indeed a marked row has
original length at most $D$, and every inner index is at most
$d$. The distinguished heights and item sizes have totals
\[
\begin{array}{c|cc}
 &\text{distinguished heights}&\text{item sizes}\\ \hline
1&M&T_0-bu\\
2&M-ku&T_0-(a+b)u-b^2 .
\end{array}
\]
For example, at the second step a marked row of original index
$j$ meets $\lambda_j-b-u$ remaining ordinary columns. In both
steps the overlap $C$ of Lemma~\ref{lem:ppv-star} is
\[
        C=M-T_0+O((k+a+b)^2)=M-T_0+o(V).
\]
In the first case of our choice of segment this gives
$C\ge2kR$ and $C+2kQ\le W$, since $kQ=o(V)$,
$\Delta=\Omega(V)$ and an empty segment has no marks or
full columns. For an empty segment the second overlap is
$M-k^2\ge4kR-k^2\ge2kR$.

In the second case $C=2kR+W/4+o(W)$. This lies between
$2kR+2kQ$ and $M_h-hu$, since $W=\Omega(V)$ and
$C=O(kR)=o(M_h)$. Use \eqref{eq:ppv-shorter} in both
operations with the same prefix length $h$.
Since $k(R-R_2)\le ku=o(V)$ and $hR=o(V)$, both first
rows have length at most $W/4+o(W)<W$.
Thus in either case we obtain partitions $\rho,\sigma$ such that
\begin{equation}\label{eq:ppv-induction}
 (S^\lambda)^{\otimes2}\ \supseteq\
        S^\rho*S^\sigma*(S^\theta)^{\otimes2},
\end{equation}
where $\theta$ results from deleting the same indices
$F\cup J$ on both axes. Here we used transitivity of induction
and the invariance of a tensor square under transposing its
source. The diagram $\theta$ is self-conjugate, has first part
at most $R$ and has size $n-O(Z)$ by the table.
More precisely,
\[
               |\theta|=n-2(M+T_0)+(k+a+b)^2,
\]
since all removed indices are inner.

By Lemma~\ref{lem:ppv-star}, for each $\omega=\rho,\sigma$
we have
\[
    \omega_1\le W,\quad
    \omega_{5k+1}\le2kQ,\quad
    \omega_{5k+a+1}\le b,\quad
    \ell(\omega)\le 5k+a+2kQ\le 4kQ .
\]
Split both diagrams after rows $5k$ and $5k+a$. Use row union on the
top pieces, componentwise addition on the middle pieces, and
row union on the tails. Let $\xi$ be the sorted union of
the three outputs. Each pair gives a Littlewood--Richardson
coefficient one, by the highest weight rule for componentwise
addition and its conjugate for row union. The semigroup property
then gives $c^\xi_{\rho,\sigma}>0$, as in the proof of
\cite[Theorem~1.2(1), \S4.5]{Sharp}. Indeed the semigroup
property for componentwise addition follows by multiplying
highest weight vectors in the polynomial ring on two matrices
with common left action and independent right actions, using
the Cauchy decomposition. Simultaneously transposing the three
labels gives the assertion for row union.

In particular $\xi$ fits in the sorted union of rectangles
\[
           (W^{10k}),\qquad ((4kQ)^a),\qquad (b^{8kQ}).
\]
They fit in $\mu$ in this order. The first uses $10k\le K$ rows.
For the second, $10k+a\le A$ and $4kQ\le q_0$. If $b>0$,
column $b$ of $\mu$ has height at least $q_0>10k+a+8kQ$
for large $n$. This accommodates the third.

Take a constituent $\tau$ of the nonempty skew character of
$\mu/\xi$. Then $c^\mu_{\xi,\tau}>0$, $|\tau|=|\theta|$
and $\tau\subseteq\mu$. By \eqref{eq:k-tools},
\[
           H(\theta)^2 H(\tau)
     \le 4R^2 B_0Z=O(Z^3/N^{3/5}+Q^2Z)=o(|\theta|^2).
\]
Thus \eqref{eq:ppv-sub-hook} and Lemma~\ref{lem:ppv-source-degree}, applied to
$\theta\subseteq\lambda$, give
\[
       g(\lambda,\lambda,\mu)
       \ge g(\theta,\theta,\tau)\ge e^{-O(n)}f^\tau
       \ge e^{-O(n)} f^\mu.
\]
The first inequality follows by the Littlewood--Richardson
rule in \eqref{eq:ppv-induction}. The last uses
$f^\mu\le n^{n-|\tau|} f^\tau$ by branching or the hook
formula, and $Z\log n=o(n)$. The constants in the loss
depend only on the fixed source parameters and $B_0$, not on
$\gamma$. Taking $C_2$ sufficiently large gives a contradiction.
This proves \eqref{eq:near-cap}. Its final consequence follows
from $W+D(A+B)\ge2\sqrt{DW(A+B)}$.
\end{proof}

\section{The two multiplicities and the probability of failure}
\label{sec:ppv-two}

We compare the ordinary multiplicity with its two parts by
an absolute bound on their difference. The bound depends
only on the target degree.

\begin{lemma}\label{lem:trace-degree}
For all $\lambda,\mu\vdash n$,
\[
 |g^+(\lambda,\mu)-g^-(\lambda,\mu)|\le e^{O(n)}\sqrt{f^\mu}.
\]
\end{lemma}
\begin{proof}
Let $\pi$ have $l$ cycles and $j$ fixed points. Its centralizer
order satisfies $z(\pi)\ge l!/2^n\ge e^{-O(n)}n^l$, since the
orderings of the cycle lengths are compositions of $n$ and
$(n/l)^l\le e^{n/e}$. A permutation with $b$ cycles has
centralizer order at most $n^b$, since for $m_i$ cycles of
length $i$ one has $i^{m_i}m_i!\le n^{m_i}$. As $\pi^2$
has at most $2l-j$ cycles, column orthogonality gives
\[
 \frac{|\chi^\lambda(\pi^2)|}{z(\pi)}
 \le\frac{\sqrt{z(\pi^2)}}{z(\pi)}
 \le e^{O(n)}n^{-j/2}.
\]
Restrict $S^\mu$ to the $r=n-j$ moved letters. Each constituent
$S^\nu$ has character at $\pi$ bounded in absolute value by
$e^{O(r)}\sqrt{f^\nu}$. Indeed, for $r\ge2$ the fixed-point-free
bound of Teyssier and Th\'evenin \cite[Example~1.4(b) and Theorem~1.6]{TT} gives
$(f^\nu)^{1/2+O(1/\log r)}$, and $(f^\nu)^2\le r!$.
For $r=0$ the character is one. By branching the sum of the
multiplicities is at most $n^j$, so Cauchy--Schwarz gives
$|\chi^\mu(\pi)|\le e^{O(n)}n^{j/2}\sqrt{f^\mu}$.
Multiply the bounds and sum over at most $2^n$ cycle types,
using that the difference of the square characters is
$\chi^\lambda(\pi^2)$.
\end{proof}

\subsection{Uniform comparison with the degree}

We now combine the estimates for ordinary multiplicities
with the trace bound and the two signs in
Proposition~\ref{prop:ppv-linear}.

\begin{proposition}\label{prop:all-range}
For each fixed $s\ge3$ there is a constant $C_s$ with the
following property. For large $n$ take $\lambda\in\mathcal R_n(s)$
and suppose that some $\mu\vdash n$ satisfies
\begin{equation}\label{eq:deficient}
            g_*(\lambda,\mu)<e^{-C_s n} f^\mu .
\end{equation}
Then $H(\mu)\le B_0Z$ with $B_0=8000(1+s)$.
For every prescribed constant $A_0>0$ the constant $C_s$
can be chosen large enough to give
\[
             g(\lambda,\lambda,\mu)<e^{-A_0n}f^\mu
\]
as well. In particular we can apply Proposition~\ref{thm:deterministic}.
\end{proposition}

\begin{proof}
First consider $H(\mu)>B_0Z$, so that
$w=\max(\mu_1,\mu'_1)>4000(1+s)Z$.
There is a constant $C'$ such that for all these targets
\[
               g(\lambda,\lambda,\mu)\ge e^{-C'n} f^\mu .
\]
Otherwise take a sequence for which the ratio $f^\mu/g(\lambda,\lambda,\mu)$ exceeds every fixed
exponential, interpreting division by zero as infinity.
On a subsequence $w/n$ has a limit. A zero limit contradicts
Corollary~\ref{cor:ppv-sublinear}, and a positive limit
contradicts Proposition~\ref{prop:ppv-linear-dim}.

Let $C''$ be an absolute constant such that the bound of
Lemma~\ref{lem:trace-degree} is $e^{C''n}\sqrt{f^\mu}$.
If $\log f^\mu\ge 2(C'+C''+1)n$, this is at most
$e^{-n}g(\lambda,\lambda,\mu)$, so each sign has multiplicity
at least $e^{-C'n} f^\mu/4$. Otherwise
$w\ge x_0 n$ for some fixed $x_0>0$, since
$f^\mu\ge n!/(2w)^n$. For such targets outside $E_n$,
Proposition~\ref{prop:ppv-linear} gives both signs, so that
$g_*\ge1$. On $E_n$ the ordinary lower bound suffices.
These conclusions give a single exponential lower bound
for $g_*/f^\mu$ when $H(\mu)>B_0Z$.

If $H(\mu)\le B_0Z$, then
$\log f^\mu\ge\log(n!)-n\log(B_0Z)\ge(1/4-o(1))n\log n$.
Consequently whenever $g(\lambda,\lambda,\mu)\ge e^{-A_0n}f^\mu$
the trace bound gives both signs with multiplicity at least
$e^{-A_0n}f^\mu/4$. Increasing $C_s$ as needed proves the claim.
\end{proof}

In the remainder choose $A_0$ large enough for
Proposition~\ref{thm:deterministic} and for the same degree
comparison after the two modified removals below. Indeed, all
three constructions use \eqref{eq:ppv-sub-hook} on a subdiagram
of $\lambda$ of size $n-O(Z)$ with the same ambient tail bound.
Thus a single constant in the exponential loss works throughout.

\begin{proof}[Proof of Theorem~\ref{thm:main} and Corollary~\ref{cor:count}]
Take $C\ge C_3$. For every fixed $\eta>0$,
Propositions~\ref{prop:all-range} and \ref{thm:deterministic}
give, for all sufficiently large $n$,
\[
       \mathcal H_n(C)\subseteq
       \mathcal R_n(3)^c\ \cup\
                 \{M_{J_0}\ge (2-\eta)Z\}.
\]
By \eqref{eq:random-upper} and \eqref{eq:random-prefix-upper},
letting $\eta$ decrease to zero yields
$\liminf_n -P^{-1}\log\mathbb P_n(\mathcal H_n(C))\ge4t$.
The same bound holds conditionally on either value of $\sigma$.
Conversely Proposition~\ref{prop:random-lower} gives
$\limsup_n -P^{-1}\log\mathbb P_n(F_{\nu_n})\le4t$
also with either sign prescribed, by letting $\epsilon$
decrease to zero. Use the inclusions
\[
       F_{\nu_n}\subseteq G_{\nu_n}\subseteq\mathcal F_n
           \subseteq\mathcal D_n\subseteq\mathcal H_n(C)
\]
and the identity $4tP=\sqrt{\pi/\sqrt6}\,n^{1/4}\sqrt{\log n}$.
The counting formula follows on multiplying the conditional
success probability by the number of sources of sign $\xi$.
Indeed \eqref{eq:random-sign} has an error exponentially small
in $N$, and $P=o(N)$.
\end{proof}

\section{Vanishing rates for families of nearly rectangular targets}
\label{sec:ppv-rectangle}

Panova uses targets with nearly equal rows in her examples
and in the optimization of the first-row obstruction
\cite[Theorem~1.5 and Proposition~9.4]{Panova}.
For a random source we can vary the number of rows and compute
the cost of missing one or all of the resulting targets.
The two contributions to the rate come from the width of the
target and the area of a prefix of the random diagram.

Put $Q=\lceil D\rceil$, $K_*=\lceil100(N^{1/3}+1)\rceil$ and
\[
       s(\mu)=\frac{\mu_1+D\ell(\mu)}{Z},\qquad
       A(\mu)=\#\{i:\mu_i\ge20N^{1/3}Q\}.
\]
Recall the first-row obstruction $F_\mu$ and the vanishing
event $G_\mu$ from Section~\ref{sec:ppv-intro}.
The estimates below hold simultaneously without a bound on
the cardinality of the family.

\begin{theorem}\label{thm:ppv-rectangle}
Let $\mathcal T_n$ be any nonempty family of partitions of $n$.
Write $s_-$ and $s_+$ for the minimum and maximum of $s(\mu)$
on $\mathcal T_n$. Assume $s_+=O(1)$ and, uniformly on the family,
\begin{equation}\label{eq:ppv-rectangle-profile}
       \mu_1-\mu_{K_*}=o(Z),\qquad
       \ell(\mu)-A(\mu)=o(n/Z).
\end{equation}
Take $S$ fixed with $s_+\le S$, and set $s_0=3(1+S)$.
For any events satisfying
\[
           F_\mu\subseteq E_\mu
              \subseteq\{g_*(\lambda,\mu)<e^{-C_{s_0}n} f^\mu\}
\]
with $C_{s_0}$ as in Proposition~\ref{prop:all-range}, we have
\[
 \begin{aligned}
 -\log\mathbb P_n\Bigl(\bigcup_{\mu\in\mathcal T_n} E_\mu\Bigr)
      &=(2t s_-+o(1))P,\\
 -\log\mathbb P_n\Bigl(\bigcap_{\mu\in\mathcal T_n} E_\mu\Bigr)
      &=(2t s_++o(1))P .
 \end{aligned}
\]
Both statements remain true conditionally on either value of
$\sigma(\lambda)$. In particular they hold for $F_\mu$, for
$G_\mu$ and for the absence of either specified flip sign.
\end{theorem}

Indeed $s_+=O(1)$ excludes all four members of $E_n$ for
large $n$, so the absence of either specified sign is among
the events allowed by the theorem.

For example, let $\mu=R_{n,j}$ with $j\sim\gamma n/Z$ for fixed $\gamma>0$. Since $K_*=o(j)$
and $N^{1/3}Q=o(Z)$, the theorem gives
\begin{equation}\label{eq:ppv-rectangle-rate}
    -\log\mathbb P_n(G_\mu)
        =\bigl(2t(\gamma+\gamma^{-1})+o(1)\bigr)P .
\end{equation}
The minimum $4t$ occurs only at $\gamma=1$.
Taking all integers $j$ with $jZ/n$ in a fixed interval
$[a,b]\subset(0,\infty)$, $a<b$, gives respectively the minimum
and maximum of $2t(\gamma+\gamma^{-1})$ on that interval.
The theorem also applies to targets with substantial variation
in their row lengths. If
$j=\ell(\mu)\sim\gamma n/Z$, $\mu_1\sim\mu_{K_*}\sim\beta Z$ and
$\mu_j\ge b_0Z$ for a fixed $b_0>0$, the rate is $2t(\beta+\gamma)$.

\begin{proof}[Proof of Theorem~\ref{thm:ppv-rectangle}]
We have $s_-\ge2$ by $\mu_1\ell(\mu)\ge n$. Fix
$0<\zeta<1/10$ and put $\epsilon=\zeta/(4(S+1))$.
Take any $s=s_n\in[2,S]$.

\medskip\noindent\emph{An upper bound uniform in the target.}
On $\mathcal R_n(s_0)$ suppose $E_\mu$ holds for some member
of the family with $s(\mu)\ge s$. By
Proposition~\ref{prop:all-range} and \eqref{eq:near-cap},
\[
            M_{J_0}\ge\mu_K+D A(\mu)-o(Z)
                        \ge(s-o(1))Z.
\]
Indeed the orientation is unchanged since $\ell(\mu)=O(n/Z)$
and $\mu_K\ge\mu_{K_*}=\mu_1-o(Z)\ge Z/S-o(Z)$.
By Proposition~\ref{prop:random}, the probability that any
such event occurs is at most $\exp(-(2ts+o(1))P)$.
For varying $s$ this follows by first restricting to any
subsequence on which $s$ converges and taking a fixed slightly
smaller threshold in \eqref{eq:random-prefix-upper}.
The exceptional rate $8ts_0/5$ exceeds $2tS$.

\medskip\noindent\emph{Simultaneous obstruction for $s(\mu)\le s$.}
Put $L=\lceil(s+\zeta)Z\rceil$, $m=n-(2L-1)$ and
$x=(1+\epsilon)D$. With $u=t\epsilon$, the right side of
\eqref{eq:arm-tail} is $o(P)$ since
$(1-\epsilon/2)(1+\epsilon)>1$.
Thus $T_x\le\epsilon Z$ with probability tending to one
after conditioning on size $m$. Each resulting core $\theta$
has $\theta_1\le x+\epsilon Z<L$. Adjoin the first hook as
in Proposition~\ref{prop:random-lower}. Simultaneously for
all $\mu\in\mathcal T_n$ with $s(\mu)\le s$, writing $j=\ell(\mu)$,
\[
 \begin{aligned}
      |\lambda\cap\mu|
      &\le \mu_1+j+jx+\epsilon Z\\
      &\le (s+\epsilon(S+1)+o(1))Z<L .
 \end{aligned}
\]
By injectivity and Lemma~\ref{lem:sc-count} this common
obstruction, even with the sign prescribed, has probability
at least
$(1/2+o(1))\operatorname{sc}(m)/\operatorname{sc}(n)
=\exp\{-(2t(s+\zeta)+o(1))P\}$.

For the union take $s=s_-$, using the upper bound for all targets
and obstruction for a minimizer. For the intersection take
$s=s_+$, using the upper bound for a maximizer and obstruction for
all targets. Since $F_\mu\subseteq E_\mu$, letting
$\zeta\downarrow0$ proves both assertions.
\end{proof}

\section{Conditional shape of the source and missing targets}
\label{sec:conditional}

For each source $\lambda$ let $\mathcal B(\lambda)$ be any set
of targets satisfying
\[
 \{\mu:\lambda\in F_\mu\}\ \subseteq\ \mathcal B(\lambda)
   \subseteq\ \{\mu:g_*(\lambda,\mu)<e^{-C_3n} f^\mu\},
\]
where $C_3$ is as in Proposition~\ref{prop:all-range}. We may
take all missing constituents of the tensor square, or all
labels that fail the prescribed support conditions for the
two signs. Write $\mathcal U_n=\{\mathcal B(\lambda)\ne\varnothing\}$.
By Theorem~\ref{thm:main} its probability is
$\exp(-(4t+o(1))P)$, also with either sign of $\sigma$ prescribed.
Use symmetric difference of diagrams as subsets of $\mathbb N^2$
and put
\[
  T(\lambda)=\max_{\mu\in\mathcal B(\lambda)}
             \min_{\omega\in\{\mu,\mu'\}}
                          |\omega\triangle\nu_n|/n
         \qquad(\lambda\in\mathcal U_n).
\]

\begin{theorem}\label{thm:conditional}
Conditionally on $\mathcal U_n$, we have
\[
          \lambda_1/Z\longrightarrow 2,\qquad
          \lambda_2/Z\longrightarrow 0,\qquad
          T(\lambda)\longrightarrow0
\]
in probability.
\end{theorem}

\begin{theorem}\label{thm:conditional-rate}
For $0<h\le10^{-3}$ let $\mathcal B_n(h)$ be the event that
$\mathcal U_n$ holds and
\begin{equation}\label{eq:typical-failure}
     \max\bigl\{|\lambda_1/Z-2|,\lambda_2/Z,T(\lambda)\bigr\}
           \ge h .
\end{equation}

Let $\mathcal C_n(h)$ be the event that $\mathcal U_n$ holds and
$T(\lambda)\ge h$. For
$\mathcal E_n(h)=\mathcal B_n(h)$ or
$\mathcal E_n(h)=\mathcal C_n(h)$ we have
\[
 \lim_{n\to\infty}
 -\frac1P\log\mathbb P_n(\mathcal E_n(h)\mid\mathcal U_n)
     =\frac{2t h^2}{4-2h}.
\]
Both theorems hold also with either value of $\sigma(\lambda)$ prescribed.
\end{theorem}

The first theorem follows from the second by monotonicity.
To obtain the exact rate we shall need two improvements of
the removal argument. Splitting the long columns of a source
into two groups of substantial size allows us to shorten the
first row of each label in the removal. If a target has long
lines in both directions, we can use singleton columns of
the source to fill its second direction.

\begin{proof}[Proof of Theorem~\ref{thm:conditional-rate}]
Put $f(x)=2+x^2/(4-2x)$ for $0\le x<2$.
We prove the rate $2tf(h)$ before conditioning on
$\mathcal U_n$. Throughout the proof we may replace $\mathbb P_n$ by
$\mathbb P_n(\,\cdot\mid\sigma(\lambda)=\xi)$ for either fixed
$\xi=\pm1$.
For $h<h'<1$ take $\mu=R_{n,j}$ with
$j\sim r n/Z$, where $r=(1-h'/2)^{-1}$.
Then $|\mu\cap\nu_n|/n\to1/r$ and
$|\mu'\cap\nu_n|\le\ell(\mu)\ell(\nu_n)=o(n)$.
Thus $F_\mu\subseteq\mathcal C_n(h)$ eventually. By
Theorem~\ref{thm:ppv-rectangle} applied to $F_\mu$,
\[
 \limsup_{n\to\infty}-\frac1P\log\mathbb P_n(\mathcal C_n(h))
       \le 2t(r+r^{-1})=2tf(h').
\]
Let $h'\downarrow h$.

Suppose the lower limit of
$-P^{-1}\log\mathbb P_n(\mathcal B_n(h))$ is less than $2tf(h)$.
Choose $2<m_0<f(h)$ such that $2tm_0$ exceeds this lower limit.
Since $24t/5>2tf(h)$, Proposition~\ref{prop:random} gives
a sequence of sources in $\mathcal B_n(h)\cap\mathcal R_n(3)$
with $M_{J_0}\le m_0 Z$. Choose $\mu\in\mathcal B(\lambda)$
attaining the maximum in the definition of $T$.
Apply Proposition~\ref{prop:all-range}, then use the notation
and construction in Proposition~\ref{thm:deterministic}.
Only the ordinary multiplicity bound will be used after
orienting $\mu$, since the ordinary multiplicity and the
degree are unchanged by transposition.
Passing to a subsequence we may assume
\[
  M/Z\to m,\qquad L/Z\to l,\qquad W/Z\to w,\qquad
  \mu'_K/Z\to v_*.
\]
By \eqref{eq:near-cap}, $W/Z$ is bounded away from zero, and
\[
 \frac1w-o(1)\le\frac{(A+B)Z}{n}\le m-w+o(1).
\]
In particular, putting $e=m-w-1/w$ and $\beta=m_0-2$, we have
\[
  0\le e\le\beta<h^2/3,\qquad 0.99<w<1.01 .
\]

\medskip\noindent\emph{Forcing one exceptional principal hook.}
We claim that $m-l\le1200e$. Otherwise take
$1200e<\gamma<\min(1,m-l)$ and $\alpha=\gamma/10000$.
Split the distinguished columns into two groups each of total
height at least $\gamma Z/4$. Take the longest alone if it
meets this bound, since $M-L>\gamma Z$ eventually. Otherwise
take a shortest prefix meeting the bound, of total height
at most $\gamma Z/2$.

Use a list of $A-K+B$ inner indices as in
Section~\ref{sec:ppv-support}. Its total is at least
$(1/w-o(1))Z$ since $KD=o(Z)$ and $Dn/Z=Z$.
Use a shortest initial segment with $T_0\ge(1/w-\alpha)Z$.
In each of the two removals we have
\[
     p=(1/w-\alpha+o(1))Z,\qquad C=(w+e+\alpha+o(1))Z .
\]
Write $L_i$ for the distinguished heights in the current
removal, and temporarily denote its cutoff $R$ or $R_2$ by
$R_*$. In either case $kR_*=o(Z)$ by \eqref{eq:k-tools}.

Call a distinguished column large if $L_i\ge100R_*$. The discarded
height in passing to large columns is at most $100kR_*=o(Z)$.
The loss from the first to the second removal in the distinguished
heights is $k(k+a)=o(Z)$. Thus in either removal each group has
large columns of total height at least $\gamma Z/5$.
Distribute all items among large columns in proportion to
their heights, identically on the left and right within each removal. Rounding
each cumulative sum down to an item boundary changes each
load $x_i$ by at most $2Q$. The proportion tends to
$(1/w-\alpha)/m\in(0.49,0.51)$, so
\[
                  L_i/3\le x_i\le 2L_i/3
\]
for all large columns. Each remaining height is at least $R_*$.
Use the common-position layout of \cite[Lemma~4.2]{Sharp}.

Write $O$ for the common positions, $X$ for those distinguished
only on the left, and $Y_0$ for those distinguished only on the
right. Use the word pair $v$ after projection and the vector
$v_2$ after symmetrizing the merged full columns and alternating
the merged marks, as in the proof of \cite[Lemma~4.2]{Sharp}.
More precisely, $v$ is the sum of the surviving word pairs on
$O\cup X\cup Y_0$ with their signs. Upon restriction to the
prescribed high and low directions on $X,Y_0$ and the reference
low word on the marks, $v_2$ agrees with a positive multiple of
$v$. Indeed the remaining permutations act separately in the
two directions and the high letters opposite each prescribed
mark alternate in a single distinguished column. This equality
holds coefficient by coefficient, including zeros.

Tag the high letters divisible by four. In a large column of
height $L_i$ there are between $L_i/5$ and $L_i/3$ tagged letters.
Choose a surviving word pair of $v$ with the reference marks.
On the left, in every large column of the first group use no
tagged letter on $X$. In every large column of the second group
use \emph{all} its tagged letters on $X$. This is possible
because $x_i\in[L_i/3,2L_i/3]$, while the number of high
untagged letters is at least $3L_i/4-R_*>2L_i/3$.
Fill the prescribed low slots on $O$ and complete both layers
bijectively in each column. This coordinate has nonzero
coefficient in $v_2$.

Take $r_0=\lfloor\gamma Z/1000\rfloor$ disjoint pairs in $O$.
In each pair the first position carries a tag on the left in
a large column of the first group, and the second belongs on
the left to a large column of the second group. The first
group supplies at least $\gamma Z/25$ such positions and the
second at least $\gamma Z/15$. If $\pi_i$ interchanges the
positions of pair $i$, put
\[
                   v_3=\prod_{i=1}^{r_0}(1-\pi_i)v_2.
\]
The chosen coefficient is unchanged. Any nonempty subset of
these interchanges puts a tag in a second-group large column
on $O$ with its $X$-letters fixed. That tag is either outside
the column alphabet or already used on $X$. The coefficient
in $v$ is zero and so is the one in $v_2$, by the restriction
just described. Thus $v_3\ne0$.

For permutations of $O$, every label generated by $v_3$ has
first row at most $C-r_0$. By Pieri's rule each alternating pair
adds a vertical strip of length two, and there are $C-2r_0$
single positions left. For permutations of $X\cup Y_0$ the
first-row bound is $2kQ$. Indeed the individual bounds $kQ$
on $X$ and $Y_0$ hold on the corresponding cyclic module
of $v$ for their direct product. Induction to their union
gives the sum bound, and the operators forming $v_2,v_3$
act within this union or on its complement. On restricting
to the product for $O$ and $X\cup Y_0$ and then inducing,
we therefore obtain
\[
                    \rho_1\le C-r_0+2kQ<W
\]
for every label generated by $v_3$. Indeed, after division by $Z$
the bound is $w+e+\alpha-\gamma/1000+o(1)<w$.
The remaining shape bounds hold because the cyclic
span of $v_3$ lies in that of $v_2$. The argument applies in both removals. The same
Littlewood--Richardson constituent and hook product estimate
as in Section~\ref{sec:ppv-support} now give a contradiction.

Consequently $|l-2|\le1200\beta$ and
$\limsup\lambda_2/Z\le1201\beta<h$ by $M_{J_0}\le m_0Z$.

\medskip\noindent\emph{Excluding targets long in both directions.}
We claim that $v_*\le20e$. Otherwise take
$20e<\gamma<\min(1,v_*)$. Then $B\ge K$, since
$\mu'_K\ge\gamma Z>q_0$ eventually.
Set $s=\lfloor\gamma Z/10\rfloor$. Use at most $A-K$ regular
full columns and $B-2$ marks, choosing the shortest initial
segment with $T_0\ge(1/w-\gamma/20)Z$. It exists since
$(K+2)D=o(Z)$.
In the first removal only, also remove $s$ whole ordinary
columns of height one. There are at least $(2-2401\beta-o(1))Z$
such columns. No mark has index one. In both directions assign
these singleton columns to the first distinguished column,
then assign the regular items greedily as before.
The first distinguished height $L$ exceeds $s+R$ and the
total remaining capacity exceeds the regular demand by
at least $kR$. Indeed the overlap in this removal is
\[
               C=M-T_0-s+o(Z)=(w+e-\gamma/20+o(1))Z.
\]
In the second removal, after transposition, the first
distinguished height is $L-k-a-s$, still larger than $R$.
The singleton columns were beyond every inner index and met
only the first row. All other distinguished heights and the
regular items are unchanged from the table of
Section~\ref{sec:ppv-support}. Thus the second overlap is
also $(w+e-\gamma/20+o(1))Z$. Both overlaps are smaller than
$W$ by a fixed positive multiple of $Z$. The residual $\theta$ is unchanged,
because the second removal deletes the original first row.

For the first removal the projection argument applies without
change. Keep the singleton positions separate from the regular
merged symmetrizations and mark alternations. They form two
alternating blocks of length $s$, one in each direction. In
each such block the ordinary letters are all $1$ and the
opposing letters alternate in the first distinguished column.
The nonvanishing test for $v_2$ remains valid, since the
extra positions have been left fixed. The first two row
bounds from Lemma~\ref{lem:ppv-star} still hold, as $1$ is in
the allowed low alphabet. The symmetric common blocks,
the $a$ symmetric merged columns and the $b+2$ alternating
blocks give $\rho_{5k+a+1}\le b+2$.
Before alternating the $b$ marks, the ordinary symmetric-block
count on the positions outside the two singleton blocks is
at most $5k+a+2kQ\le4kQ$, exactly as in
\cite[Lemma~4.2]{Sharp}. Adding two vertical strips of size $s$
to a diagram of height at most $4kQ$ puts at most two boxes
in any new row. These bounds pass to the cyclic span after
alternation. Thus the two labels satisfy
\[
\begin{gathered}
 \rho_1,\sigma_1\le W,\qquad \rho_{5k+1},\sigma_{5k+1}\le2kQ,\\
 \rho_{5k+a+1}\le b+2,\quad
 \rho'_1\le4kQ+2s,\quad \rho'_3\le4kQ,\qquad
 \sigma_{5k+a+1}\le b,\quad \sigma'_1\le4kQ .
\end{gathered}
\]

Again take row union of the top parts, componentwise sum of
the middle parts and row union of the tails. The top and
middle parts fit as before. The first two columns of the tail
union have height at most $8kQ+2s$. They fit below the first
$10k+a$ rows because
\[
              10k+a+8kQ+2s<\gamma Z\le\mu'_K .
\]
Columns $3$ through $b+2$ of the tail union have height at most
$8kQ$ and fit since $b+2\le B$ and $10k+a+8kQ<q_0$. Sorting all
these rows preserves containment in $\mu$. As before, the
residual square supplies the remaining label, a contradiction.

\medskip\noindent\emph{Distance to the optimal rectangle.}
Let $R_n$ be the rectangle of width $\lfloor wZ\rfloor$
and height $\lfloor n/(wZ)\rfloor$. Outside the first $A$
rows of $\mu$ there are at most
$((1/w+e)v_*+o(1))n$ cells by coverage, since the first
$K$ columns cost $o(n)$. Among the first $A$ rows, the first
$K$ cost $o(n)$ and the others have width at most $W$.
At most $(e+o(1))n/Z$ of these rows lie below $R_n$.
Thus, since $|R_n|=n+o(n)$, we obtain
\[
 \limsup\frac{|\mu\triangle R_n|}{n}
 \le 2((1/w+e)v_*+we)\le50e .
\]
Put $x=2(1-\min(w,1/w))$. Then
$|R_n\triangle\nu_n|/n\to x$ and $f(x)=w+1/w$.
Both source deviations are eventually less than $h$, so the chosen
witness forces $h\le x+50e$. As $f$ is increasing and
$f'(y)\le10^{-3}$ for $0\le y\le10^{-3}$, we get
$f(h)\le f(x)+e=m\le m_0$, a contradiction.
The inclusion $\mathcal C_n(h)\subseteq\mathcal B_n(h)$ gives
the unconditional rate $2tf(h)$ for both events. Subtracting
the rate $4t$ of Theorem~\ref{thm:main} proves the result.
\end{proof}

\section{A sharper estimate for the probability of failure}
\label{sec:sharp-rate}

At the leading scale the single target $\nu_n$ has the same
rate as failure anywhere. At finer scales there is a distinction.
The minimum occurs at a number of rows slightly below $n/Z$.
We find it by weighting the joint distribution of the longest
arms of the core, since these arms determine the cost of
extending the first hook.

Recall that $j=N/P=n/Z$ and $u=\log n$. Put
\[
 I(x)=\frac{2tN}{x}+x\left(1+\log\frac{N}{4tx}\right),
       \qquad j/4\le x\le4j .
\]
Let $x_*$ minimize $I$ on this interval and set $I_*=I(x_*)$.
For large $n$ the minimizer is unique and interior, with
\begin{equation}\label{eq:rate-minimum}
 \frac{2tN}{x_*^2}=\log\frac{N}{4tx_*},
 \qquad
 \frac{x_*}{j}=1-\frac{\log u-\log(128t^3)}{u}
                         +O\left(\frac{(\log u)^2}{u^2}\right).
\end{equation}

\begin{theorem}\label{thm:sharp-rate}
For any of the events $\mathcal A_n=\mathcal F_n,\mathcal D_n$
or $\mathcal H_n(C)$, with $C$ sufficiently large, we have
\begin{equation}\label{eq:sharp-rate}
 -\log\mathbb P_n(\mathcal A_n)= I_*+O(PN^{-1/20}).
\end{equation}
For every integer $b$ with $3j/4\le b\le5j/4$ and
$\mu=R_{n,b}$, uniformly for
\[
         F_\mu\subseteq E_\mu\subseteq
               \{g_*(\lambda,\mu)< e^{-Cn} f^\mu\},
\]
we have
\[
          -\log\mathbb P_n(E_\mu)=I(b)+O(PN^{-1/20}).
\]
Both estimates also hold conditional on either value of $\sigma(\lambda)$.
\end{theorem}

To locate the minimum, observe that $I^{\prime\prime}(x)=4tN/x^3-1/x\asymp u/j$ on the indicated
interval and $I'(j)=(\log u-\log(128t^3))/2$. These give
\eqref{eq:rate-minimum} by Taylor expansion at $j$, since
$I''(j)=(u/2-1)/j$ and $I'''(x)=O(u/j^2)$. Thus
\[
 I_*=4tP+\frac{8tP}{u}
   \left(\frac{\log u}2+1-\frac{\log(128t^3)}2\right)
     +O\left(P\frac{(\log u)^2}{u^2}\right).
\]
The difference $I(\lfloor j\rfloor)-I_*$
is asymptotic to $j(\log u)^2/(4u)$. Indeed the quadratic
decrease from $j$ to $x_*$ is asymptotic to
$I'(j)^2/(2I''(j))$, and rounding $j$ costs $O(\log u)$.
This difference grows faster than the error in
\eqref{eq:sharp-rate}. As $G_{\nu_n}\subseteq\mathcal F_n$,
we obtain
\[
 -\log\mathbb P_n(G_{\nu_n}\mid\mathcal F_n)
     \sim\frac{j(\log u)^2}{4u}\longrightarrow\infty,
\]
also with either value of $\sigma(\lambda)$ prescribed.
For $b$ the nearest integer to $x_*$ we have
$I(b)=I_*+O(u/j)$.

For the proof put
\[
  d_0=\lfloor D_--N\rfloor,\qquad U=\lfloor N u^2\rfloor .
\]
For an integer $b$ in $[j/4,4j]$, let $T_b^*$ be the sum of
the $b$ largest selected arms in $[d_0,U]$, and let $V_b$ be
the event that at least $b$ such arms occur. We use $T_b^*$
only on $V_b$, taking weighted integrands to be zero outside it. It is important to separate this interval
from the larger arms that may contribute most of $M_{J_0}$.

\subsection{A necessary inequality for the largest selected arms}

We now keep the actual lengths of the available arms in the two
removals. The number of arms to use is determined by the target.
We first need a more precise estimate for the area covered by its
long rows and columns.

\begin{lemma}\label{lem:sharp-prefix}
Increase the constant $C_3$ of Proposition~\ref{prop:all-range}
if necessary. Suppose that $\lambda\in\mathcal R_n(3)$ and
$g_*(\lambda,\mu)<e^{-C_3n}f^\mu$ for some $\mu\vdash n$.
Put
\[
    Q^*=\lceil 2Nu^2\rceil,\qquad q_*=20N^{1/3}Q^* .
\]
Let $b$ be the total number of rows and columns of $\mu$ of
length at least $q_*$. Then for all sufficiently large $n$
we have $V_b$ and
\[
    \frac j4\le b\le4j,\qquad
    \frac nb+T_b^*\le M_{J_0}+O\bigl(ZN^{-1/20}\bigr).
\]
The implicit constant is uniform in the source and the target.
\end{lemma}

\begin{proof}
By Proposition~\ref{prop:all-range} we have $H(\mu)\le B_0Z$
with $B_0=32000$, and we can assume
$g(\lambda,\lambda,\mu)<e^{-A_0n}f^\mu$ for a sufficiently
large fixed $A_0$. All losses in the two dimension comparisons
below are bounded by fixed multiples of $n$ on the logarithmic
scale, independently of $A_0$. We can now conjugate the target
freely, since this preserves its degree and the ordinary
multiplicity. Write $L=\lambda_1$. From the proof of
Proposition~\ref{thm:deterministic} we have
\[
      L=\Omega(Z/u^4),\qquad L\le M_{J_0}\le(3+o(1))Z .
\]

\medskip\noindent\emph{The area outside the long rows and columns.}
In the proof of Proposition~\ref{prop:mass} take
\[
    \varepsilon=N^{-1/20}/8,\qquad q=N^{34/25},\qquad R_0=O(u),
\]
where the integer $R_0$ is the source cutoff in that proof,
chosen so that $2Ce^{-c_1R_0}<\varepsilon/4$. We claim that
fewer than $8\varepsilon n$ cells of $\mu$ have both row length
and column height less than $q$.

Indeed, the exact choices of area in that proof still work.
The two families of pairs cost $O(N^{5/3})=o(\varepsilon n)$
cells, the tail error is $O(Z)=o(\varepsilon n)$, and
$R_0N=o(N^{4/3})$ is smaller than the range of the subset sums.
If there were at least $8\varepsilon n$ such cells, keep columns
containing them up to the first total area $v\ge8\varepsilon n$.
Each of these columns has height and index less than $q$.
Also $v\le8\varepsilon n+B_0Z\le16\varepsilon n$. For the first
piece of area $n-v$ the hook product is at most
$4R_0^2N^2B_0Z=o(n^2)$. For the target degree the loss is at
most $v\log n=o(n)$ on the logarithmic scale, and the source
degree estimate in Lemma~\ref{lem:ppv-source-degree} is unchanged.
Splitting the kept columns at half their area gives two pieces
of area at least $\varepsilon n$ each. As in the same proof,
each remaining triple has one selected source and one
complementary source. Its hook product is at most
\[
    8R_0NLq=O\bigl(N^{193/50}u^{3/2}\bigr)
                   =o\bigl((\varepsilon n)^2\bigr).
\]
Thus both smaller triples are positive. The large triple gives
$g(\lambda,\lambda,\mu)\ge e^{-O(n)}f^\mu$ by semigroup
monotonicity, proving the claim.

\medskip\noindent\emph{The number of available arms.}
Let $k_0,K_0,W_0$ denote the choices $k,K,W$ in
Proposition~\ref{thm:deterministic}. Since $q_0\le q_*<q$
eventually, \eqref{eq:near-cap} gives
$W_0+Db\le(3+o(1))Z$. In either orientation the lines of
index at least $K_0$ have length at most $W_0$. The preceding
coverage estimate therefore gives
\[
   bW_0\ge (1-8\varepsilon)n-2K_0H(\mu)
         \ge (1-O(N^{-1/20}))n ,
\]
since $K_0H(\mu)/n=O(N^{-1/6}\sqrt u)$. Using $Dj=Z$ and
$Zj=n$, we obtain $j/4\le b\le4j$ and
\begin{equation}\label{eq:sharp-arm-width}
          W_0\ge n/b-O(\Delta),\qquad \Delta=ZN^{-1/20}.
\end{equation}
In particular $W_0$ is of order $Z$. Each of the inner rows
in condition 3 of $\mathcal R_n(3)$ gives an arm in $[d_0,U]$,
since the row index is at most $N$. As $4j=o(n^{1/4})$,
this proves $V_b$.

\medskip\noindent\emph{Using the selected arms.}
For the larger item bound $Q^*$ take
\[
 k=\min\bigl(k_0,\#\{i:\lambda_i\ge3Q^*\}\bigr),\qquad
 R=\max(Q^*,\lambda_{k+1}),\qquad M=M_k .
\]
We have $k\ge1$ and $k_0Q^*=o(Z/u^4)$.
If $k<k_0$ then $R\le3Q^*$. Otherwise the previous cutoff
increases by at most $Q^*$. Thus \eqref{eq:k-tools} gives
\[
            kR=o(M),\qquad R=O(Z/N^{3/10}+Q^*).
\]
Put $K=100(k+1)$ and orient the target so that
$W=\mu_K=\max(\mu_K,\mu'_K)\ge W_0$. Let $A,B$ count
the rows and columns, respectively, of length at least $q_*$.
Then $A+B=b$ and $A\ge K$.

Take the inner indices corresponding to the largest $b$
selected arms in $[d_0,U]$. Their row lengths are at most
$U+N\le Q^*$, so none of these indices belongs to $[k]$.
Discard any $K$ of them. The resulting list of $A-K+B$ indices
has total row length at least $T_b^*-KQ^*$. Equal row lengths
cause no ambiguity, since we use the original indices.
We have
\[
       KQ^*=o(\Delta),\qquad (k+b)^2=o(\Delta).
\]
Suppose that $W+T_b^*>M+2\Delta$. Take the shortest initial
segment of the list whose total row length $T_0$ satisfies
$M-T_0\le W-\Delta$, allowing the empty segment. The preceding
lower bound ensures existence. If the segment is nonempty,
then $M-T_0>W-\Delta-Q^*$.

Use its first $a$ entries, up to $A-K$, as full columns and
the remaining $r$ entries as marks, so $r\le B$. Perform
the two removals of Proposition~\ref{thm:deterministic} with
the original indices, using cutoffs $R$ and
$R_2=\max(Q^*,\lambda_{k+1}-k-a)$. The second distinguished
heights are $\lambda_i-k-a$ for $i\le k$, still at least
$R_2$ since $k+a=o(Q^*)$. All items and marked indices are
bounded by $Q^*$. Both overlaps are
$M-T_0+O((k+b)^2)$. For a nonempty segment they are
$W-\Delta+o(\Delta)$, and for the empty segment they are
$M$ and $M-k^2$. In either case each overlap is at least
$2kR$ and is at most $W-2kQ^*$, since $W=\Omega(Z)$,
$kR=o(M)$ and $M=O(Z)$.

Lemma~\ref{lem:ppv-star} and the same three-part
Littlewood--Richardson construction therefore give an output
inside the sorted union of
\[
       (W^{10k}),\qquad ((4kQ^*)^a),\qquad (r^{8kQ^*}).
\]
It fits in $\mu$ since $10k+a\le A$,
$q_*>10k+a+8kQ^*$ and $r\le B$. The residual self-conjugate
source $\theta\subseteq\lambda$ has size $n-O(Z)$ and width
at most $R$. For a remaining target $\tau\subseteq\mu$ the
hook product is bounded by
\[
      4R^2 B_0Z
        =O\bigl(N^{39/10}u^{3/2}+N^{7/2}u^{9/2}\bigr)=o(n^2).
\]
Lemma~\ref{lem:ppv-source-degree} applies to
$\theta$ by containment, and $f^\tau\ge n^{-O(Z)}f^\mu$.
Thus \eqref{eq:ppv-sub-hook} and \eqref{eq:ppv-induction}
give $g(\lambda,\lambda,\mu)\ge e^{-O(n)}f^\mu$, a contradiction.
We conclude that $W+T_b^*\le M+2\Delta$. Together with
\eqref{eq:sharp-arm-width} and $M\le M_{J_0}$ this gives the
claimed inequality.
\end{proof}

\subsection{A weighted estimate for the largest arms of the core}

Use the independent law $\mathbf P^{(n)}$ of
Section~\ref{sec:random}. Set $r=e^{-2t/N}$ and
$y_m=Nr^m/(2t)$. All estimates in this subsection are uniform
for $j/4\le b\le4j$. Write $\mathbf E^{(n)}[X\mathbf1_E]$ for the integral of $X$ over $E$.

\begin{lemma}\label{lem:weighted-arms}
We have
\[
 \log\mathbf E^{(n)}[r^{T_b^*}\mathbf1_{V_b}]
           =-b\left(1+\log\frac N{4tb}\right)+O(\log n).
\]
The same estimate holds on restricting to the event that the
$b$-th largest selected arm in $[d_0,U]$ is the integer $m$
nearest to $\frac N{2t}\log\frac N{4tb}$.
\end{lemma}

\begin{proof}
Sum according to the value $m$ of this $b$-th arm. The
contribution from a given $m$ is
\begin{equation}\label{eq:weighted-arm-sum}
 \left(\prod_{a=m}^U(1-p_a)\right)e^{-tb/N}r^{2m}
 \sum_{m<a_1<\cdots<a_{b-1}\le U} r^{2\sum_i a_i}.
\end{equation}
Indeed the odds of selecting $a$ are $e^{-t/N}r^a$ and
the weight supplies a second factor $r^a$ per selected arm.
The sum in \eqref{eq:weighted-arm-sum} is at most
\[
   \frac1{(b-1)!}
     \left(\frac N{4t}r^{2m}\right)^{b-1},
\]
by comparison with the integral of the decreasing exponential
and by allowing repeated terms.
At the specified integer $m$ in the statement, $d_0<m<U$
and $y_m=2b(1+O(1/N))$. The displayed bound for the sum is
then attained up to a factor $1+o(1)$. In fact the geometric
sum over $m<a\le U$ is $(1+O(1/N))Nr^{2m}/(4t)$ since
$U-m\sim Nu^2$. Drawing $b-1$ times independently with
probabilities proportional to $r^{2a}$ on this range, the
chance of a repetition is $O(b^2/N)=o(1)$ by the largest
point probability.

For the product in \eqref{eq:weighted-arm-sum} we have,
uniformly in $m$,
\[
 \sum_{a=m}^U\log(1-p_a)
     =-y_m+O((1+y_m+y_m^2)/N),
\]
by summing $-\log(1+e^{-t/N}r^a)$. On $y_m\le20b$ the error
is $o(1)$. On $y_m>20b$ the whole sum is at most $-y_m/2$,
since $r^{d_0}=o(1)$. For $y>20b$,
$e^{-y/2}y^{2b}\le e^{-10b}(20b)^{2b}< e^{-2b}(2b)^{2b}$.
Consequently the largest contribution is, up to $1+o(1)$,
\[
        \frac{4t}N\frac{(t/N)^b}{(b-1)!}
                       e^{-2b}(2b)^{2b},
\]
attained to this accuracy at the specified integer. Here we
used the maximum of $e^{-y}y^{2b}$ at $2b$. Stirling's formula
and the polynomial number of choices for $m$ prove the lemma.
\end{proof}

\begin{lemma}\label{lem:core-size}
Let $m$ be the specified integer of Lemma~\ref{lem:weighted-arms}
and put $S_{<m}=\sum_{a<m}(2a+1)X_a$. For either sign $\xi$
and integers $l$ with $|l-n|=O(Zu)$ we have
\[
 \mathbf P^{(n)}\left(S_{<m}=l,\quad
              (-1)^{\sum_{a<m}aX_a}=\xi\right)
              \ge\exp(-O(u^3)).
\]
\end{lemma}
\begin{proof}
For $z$ in a fixed small neighborhood of $t$ replace $t$ in
the probabilities of these indicators by $z$. The expectation
of $S_{<m}$ at $z=t$ is $n+O(Z)$, since the discarded tail
has expectation $O(N(m+N)r^m)=O(Nub)=O(Z)$.
The derivative of the expectation with respect to $z$ equals
$-1/N$ times the variance, and this variance is
$\asymp N^3$ uniformly. The upper bound follows by exponential
summation, the lower bound by summing over $a<N$.
Thus for some $z=t+O(Zu/N^2)=t+o(1)$ the expectation equals
$l$. With this $z$ the probability in the lemma is
$\asymp N^{-3/2}$. Indeed the proof of
Lemma~\ref{lem:sc-count} still applies. The normalized variance
converges to $2/t$ by $m/N\to\infty$ and uniform exponential
decay, the sum of the third absolute moments is $O(N^4)$,
and all indices used for the Fourier decay and for the
sign estimate lie below $m$.

For a configuration of size $l$ the log probability as a
function of the parameter has derivative zero at $z$ and
second derivative of order $O(N)$ in absolute value, since
it is minus the variance divided by $N^2$. Changing back to
$t$ costs $O(N(z-t)^2)=O(u^3)$ in the logarithm.
\end{proof}

\subsection{Proof of the sharper probability estimate}
\begin{proof}[Proof of Theorem~\ref{thm:sharp-rate}]
We first bound the probability of a small multiplicity from
above. Take $C$ sufficiently large for Lemma~\ref{lem:sharp-prefix}.
On $\mathcal R_n(3)$ a small multiplicity implies, for some
$b$ in the range of that lemma, $V_b$ and
\[
         M_{J_0}\ge n/b+T_b^*-O(ZN^{-1/20}).
\]
For $\mu=R_{n,b}$ in the range of the theorem the integer
in the lemma is precisely its number of rows. Indeed all
rows pass the length threshold there and no column does.

On conditioning on size $n$, the arms at most $U$ contribute
at most $J_0(U+N)$ to $M_{J_0}$. The remaining contribution
is at most $J_0N$ plus the sum of a set of at most $J_0$ arms
in $(U,n]$. In the independent model, conditional on the
indicators in $[d_0,U]$, the probability of selecting a
given such set with sum $s$ is at most $r^s$.
There are at most $(n+1)^{J_0}$ choices. Now
\[
        J_0\log(n+1)+J_0(U+2N)/N=o(PN^{-1/20}).
\]
Taking expectations and using Lemma~\ref{lem:sc-count} to
condition on size and optionally on sign, the probability for
a given $b$ is bounded above by
\[
 \begin{aligned}
    &\exp\left(-\frac{2tN}b+O(PN^{-1/20})\right)
                \mathbf E^{(n)}[r^{T_b^*}\mathbf1_{V_b}]\\
    &\hspace{2em}=\exp\left(-I(b)+O(PN^{-1/20})\right)
 \end{aligned}
\]
by Lemma~\ref{lem:weighted-arms}. For failure anywhere, sum
over all $b$ in the range. The rate $24t/5$ in
\eqref{eq:random-upper} exceeds both $I_*/P$ and $I(b)/P$
for $3j/4\le b\le5j/4$, by a fixed margin for large $n$.
This gives the required upper bounds for the probabilities.

Conversely take $3j/4\le b\le5j/4$ and let $m$ be as in
Lemma~\ref{lem:weighted-arms}. Among the arms in $[m,U]$,
select $m$ and exactly $b-1$ larger arms. For each such choice
write $T$ for their sum and put
\[
             L=\lceil n/b\rceil+T+(b+1)^2+1 .
\]
In $(U,\infty)$ require exactly the arm $L-1$.
Indeed $L-1>U$, and the probability of this requirement is
\[
  \left(\prod_{a>U}(1-p_a)\right)e^{-t/N} r^{L-1}
      =(1+o(1))e^{-2tN/b}r^T,
\]
since $b^2/N=o(1)$ and $\sum_{a>U}p_a=o(1)$.
It remains to select arms below $m$ of total hook size
$n-(2L-1)-2T-b=n-O(Zu)$, as $T\le bU$, with the sign
chosen to give the prescribed sign of the whole list.
By Lemma~\ref{lem:core-size} the cost is $O(u^3)$ in the
logarithm.

Every resulting source has $\lambda_1=L$ and
\[
          |\lambda\cap R_{n,b}|
          \le\lceil n/b\rceil+T+\sum_{i=2}^b i<L.
\]
Indeed rows $2,\ldots,b$ are inner, with arms among the $b$
chosen in $[m,U]$. Distinct choices there give disjoint
events. Summing and applying the restricted estimate of
Lemma~\ref{lem:weighted-arms} yields
\[
   \mathbb P_n(F_{R_{n,b}},\ \sigma(\lambda)=\xi)
             \ge\exp\bigl(-I(b)-O(u^3)\bigr).
\]
Here conditioning on $S=n$ can only increase the probability
of the constructed event. This proves the lower bound for
each target in the stated range. Take the nearest integer to
$x_*$ to obtain the lower bound for all three global events.
\end{proof}

\subsection{Concentration of the number of long rows and columns}

Let $b(\mu)$ count the rows and columns of $\mu$ of length
at least $q_*$, as in Lemma~\ref{lem:sharp-prefix}. The
minimizer $x_*$ also determines this count for all the
offending targets of a typical exceptional source.

\begin{corollary}\label{cor:ppv-row-count}
Take any $\mathcal B(\lambda)$ and $\mathcal U_n$ as in
Section~\ref{sec:conditional}, with $C_3$ sufficiently large
for Lemma~\ref{lem:sharp-prefix}. There is a constant $K>0$
such that
\[
 \mathbb P_n\left(
   \max_{\mu\in\mathcal B(\lambda)}|b(\mu)-x_*|
       >KjN^{-1/40}\ \middle|\ \mathcal U_n\right)
      \le\exp\bigl(-\Omega(PN^{-1/20})\bigr).
\]
Among the integers $3j/4\le b\le5j/4$, every maximizer of
$\mathbb P_n(G_{R_{n,b}})$ satisfies $|b-x_*|\le KjN^{-1/40}$.
Both conclusions hold also conditional on either value of
$\sigma(\lambda)$.
\end{corollary}
\begin{proof}
Put $E=PN^{-1/20}$. For $j/4\le b\le4j$, the upper bound in
the proof of Theorem~\ref{thm:sharp-rate} gives
\[
 \mathbb P_n\bigl(\mathcal R_n(3),\
       \exists\,\mu\in\mathcal B(\lambda): b(\mu)=b\bigr)
       \le\exp(-I(b)+O(E)).
\]
This bound uses one event on the selected arms for the
entire class with count $b$. No other counts occur on
$\mathcal R_n(3)$. For $b_0$ nearest to $x_*$,
$F_{R_{n,b_0}}\subseteq\mathcal U_n$, so
$\mathbb P_n(\mathcal U_n)\ge\exp(-I_*-O(E))$.

Since $I''(x)\asymp u/j$ throughout $[j/4,4j]$ and $uj=8tP$,
there is an absolute $c'>0$ such that
\[
       I(b)-I_*\ge c'P\,((b-x_*)/j)^2 .
\]
Outside the stated window this costs at least $c'K^2 E$.
Choose $K$ large enough to absorb both error terms. Summing
over the counts costs $O(\log n)=o(E)$ in the logarithm,
and \eqref{eq:random-upper} gives a loss of order $P$
relative to $\mathcal U_n$ for the exceptional sources
outside $\mathcal R_n(3)$. This proves the conditional bound.
For the maximizers apply Theorem~\ref{thm:sharp-rate} directly
to $G_{R_{n,b}}$ and $G_{R_{n,b_0}}$ and use the same quadratic
bound, increasing $K$ if necessary. Each estimate used here
holds with either sign prescribed.
\end{proof}

\Needspace{9\baselineskip}
\section*{Acknowledgment}

I asked that we look for ways to strengthen results in OpenAI's
mathematical papers. I gave priority to problems on which several
groups had made progress and asked for a comparison with the
strongest results on the same question. For tensor squares,
this led from the construction of individual universal partitions
to their frequency among self-conjugate diagrams and the
simultaneous multiplicities in the two squares.
Astra, an AI assistant from OpenAI, identified the problem of
Pak, Panova and Vallejo,
developed and checked the proofs and drafted the manuscript.

\Needspace{8\baselineskip}

\end{document}